\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,left=1in,right=1in,top=0.89in,bottom=0.98in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
urlcolor=MidnightBlue,pdftitle={Classification of finite-pole Virasoro blocks on the torus and the sphere},pdfauthor={Nikita Lebedev}]{hyperref}
\newcommand{\tr}{\operatorname{Tr}}
\numberwithin{equation}{section}
\newcommand{\Ftor}{\mathcal F_{\rm t}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Classification of finite-pole Virasoro blocks\\on the torus and the sphere}
\author{Nikita Lebedev}
\date{January 5, 2027}
\begin{document}
\maketitle
\begin{abstract}
We classify one-point torus and four-point sphere Virasoro blocks
with finitely many poles in the intermediate weight. We use Verma
modules at arbitrary central charge. A nonempty finite pole set
requires $c=1-6(u-v)^2/(uv)$ for coprime positive integers $u,v$.
We determine the least common denominator in every finite case.
Its degree agrees with Nemkov's pole count when poles are counted
with multiplicity. It is
$\lfloor h/2\rfloor$ on the torus and
$\lfloor\sum_i h_i-(c+1)/8\rfloor$ on the sphere, where
$h$ and $h_i$ are the external weights. On the sphere the
classification reduces to congruences and parity. On the torus
we derive the modular anomaly equation at arbitrary weights.
For finite-pole torus blocks we obtain the modular transform
and reconstruct the block from $c,h$ and the first $\lfloor h/12\rfloor$ positive
levels. We also locate the first occurrence of each pole order
for generic blocks on both surfaces.
\end{abstract}

\section{Introduction}

A one-point Virasoro block on the torus sums contributions from
all levels of a highest-weight representation. At a fixed level
its dependence on the intermediate weight $\Delta$ is rational.
The possible poles come from zeros of a Gram determinant.
Ordinarily the list grows with the level. When can a finite
set of points contain all the poles?

Let $c,h\in\CC$ be the central charge and insertion weight. We use Verma modules, with coefficients specialized
as rational functions of $\Delta$, also at rational central
charge. We do not pass to irreducible quotients. We remove the
character as in \eqref{char} and write the resulting block as
$Z=\sum_{n\ge0}H_n(\Delta)q^n$ with $H_0=1$. Multiplication
by a scalar series in $q$ with constant term one preserves the
least denominator through every level. Call a block
\emph{finite-pole} if $\bigcup_{n\ge0}\operatorname{Poles}(H_n)$
in the finite $\Delta$-plane is finite. Its least common denominator,
if it exists, is the monic polynomial of smallest degree that
clears all $H_n$ simultaneously.

\begin{theorem}\label{classification}
For $h=0$ or $h=1$ one has $Z=1$ for every $c$.
For all other weights the block is finite-pole if and only if there are coprime positive integers
$u,v$ and a nonzero integer $k$ such that
\begin{equation}\label{nem}
 c=1-\frac{6(u-v)^2}{uv},\qquad
 h\in\{(ku-1)(kv-1),\ k^2uv+k(u-v)\}.
\end{equation}
In every finite-pole case $h$ is a nonnegative integer and the
least common denominator of the $H_n$ has degree $\lfloor h/2\rfloor$
in $\Delta$, counting multiplicity.
\end{theorem}

Nemkov proposed the list \eqref{nem} and the pole count
\cite[Observations 2, 3 and 6]{nem}, with partial results in
both directions for $M=1$ in his notation \cite[Appendix B]{nem}.
For one to three poles the count is implicit in
Beccaria and Macorini \cite[(5.15)--(5.19)]{bm}, whose tables
include the double pole at $c=1,h=9$.
Section~\ref{sec:kernel} gives every multiplicity and the modular
transform for the full list.

We use two expansions. The elliptic recursion, proposed by
Poghossian \cite[\S5]{pogh} and derived by Hadasz, Jask\'olski
and Suchanek \cite{hjs} and by Fateev and Litvinov \cite{fl},
describes the poles at each level. When poles meet, individual
terms need not have finite limits.
For the classification we use the recursion first to bound pole orders
without assuming a common denominator and then to prove sufficiency
by estimating whole groups of colliding terms. For related
resonance cancellations in minimal-model characters see Javerzat,
Santachiara and Foda \cite[\S5]{jsf}.
Section~\ref{sec:first} returns to these collisions. We give the
first level of every pole order in the inverse Gram matrix and
show which orders survive in the blocks. In particular, for
$u,v$ fixed we identify the very first level at which a pole of
any prescribed order can occur anywhere. Section~\ref{sec:sphere}
classifies the finite-pole four-point blocks on the sphere at
the central charges in \eqref{nem}, for any number of poles.
We compare the cases of degree one and two with \cite[\S6]{bfmm}. In \S\ref{sec:dual} the
inversion identity of Cai, Jin, Sun and Wu \cite{cjsw} turns
the obstruction at the remaining charges into a factorization
problem for ordinary differential operators.
Finally, \S\ref{sec:sharp} determines the exact sphere denominator.
Two consecutive Jacobi polynomials control cancellations at
coincident poles.

On the torus the obstruction to further examples comes from
the expansion at large $\Delta$. After a normalization its coefficients are
homogeneous quasimodular forms satisfying a heat equation.
In gauge theory, Bill\`o et al.\ \cite{billo1,billo} studied the modular
anomaly and its formulation as a heat equation. Das, Datta and Raman
\cite[(3.7), (3.14)]{ddr} inferred the equation for
the torus block via the 2d/4d correspondence and asked for a derivation
within two-dimensional conformal field theory. Kashani-Poor and Troost
\cite[\S5]{ktt} had posed the analogous question for the holomorphic
anomaly equations. See also \cite[\S1]{bfmm} on quasimodular resummation.
We derive the equation for torus blocks by computing a
simultaneous residue on a Zariski dense family of parameters. The same
calculation gives the roots of the normalizing polynomial.
The resulting identity for the constant terms extends to all
parameters. For $h\ne0,1$, this identity and the heat equation
force \eqref{nem} whenever the block has finitely many poles.

\section{The modular anomaly from screening residues}\label{sec:torus}

Let $T(q)$ denote the torus one-point block with insertion of
weight $h$ and intermediate Verma module of central charge $c$
and highest weight $\Delta$. We omit $q^{\Delta-c/24}$ and
normalize the highest-weight matrix element to one. We use the conventions of
\cite[\S\S2--3]{hjs}. For weight vectors $u,v$ of
weights $d_u,d_v$, the three-point functional $\rho$ with a
primary of weight $h$ at $1$ is characterized by
\begin{equation}\label{ward}
 \rho(L_{-k}u,v)-\rho(u,L_kv)=(d_u-d_v+kh)\rho(u,v),
 \qquad k\in\ZZ ,
\end{equation}
and $\rho(v_\Delta,v_\Delta)=1$ on the highest-weight vector.
These Ward identities reduce every descendant matrix element
to that value. If $G_n$ is the Gram matrix of the contravariant
form at level $n$ and $\rho_n=(\rho(e_i,e_j))$ in the same basis,
then $[q^n]T=\tr(G_n^{-1}\rho_n)$ in $\CC(c,h,\Delta)$. For the
screening construction it is convenient to set
\begin{equation}\label{char}
 c=1-12Q_0^2,\quad \Delta=(P^2-Q_0^2)/2,\quad
 Z(P,q)=\prod_{n\ge1}(1-q^n)\, T(q).
\end{equation}
Here and below $q=e^{2\pi i\tau}$.
We work in Laurent series at infinity, coefficient by coefficient in $q$.
Let $E_{2r}$ denote the
normalized Eisenstein series with constant term one.
We use the standard graded polynomial ring of quasimodular forms
$\CC[E_2,E_4,E_6]$, in which $\wt E_j=j$. The differentiation
$\partial_{E_2}$ is formal, holding $E_4,E_6$ fixed.
For the structure of this ring see \cite[Propositions 4 and 20]{zag}.
The grading remains direct on Fourier expansions. Indeed, if a
finite sum of forms vanishes, evaluate it at $-1/(\tau+r)$ for
all $r\in\ZZ$. By the transformation law this gives a polynomial
in $\tau+r$ whose leading coefficient is the summand of highest
weight evaluated at $\tau$. That summand must vanish, and we
continue in descending weight.

\begin{theorem}\label{main}
There are homogeneous quasimodular forms $F_j$ of weight $2j$
with coefficients polynomial in $c,h$ and $F_0=1$, uniquely
determined among such homogeneous families, even at fixed $c,h$,
by the identities
\begin{align}
 Z(P,q)&=\frac{\mathcal F(P,q)}{\mathcal F(P,0)},&
 \mathcal F(P,q)&=P^h\sum_{j\ge0}F_j(q)P^{-2j}.\label{norm}
\end{align}
They satisfy the heat equation
\begin{equation}\label{torheat}
 \partial_{E_2}\mathcal F=-\frac1{24}\partial_P^2\mathcal F.
\end{equation}
In particular $[P^{-2j}]Z$ is quasimodular of mixed weight at most
$2j$, with top weight part $F_j$. More precisely, write
$G=\log\mathcal F=h\log P+\sum_{j\ge1} G_j P^{-2j}$. Then
\[
 [P^{-2j}]\log Z=G_j(q)-G_j(0),\qquad
 24\partial_{E_2}G=-\partial_P^2G-(\partial_P G)^2 ,
\]
where $G_j$ is homogeneous of weight $2j$ for $j\ge1$.
\end{theorem}

The common $P^h$ in \eqref{norm} is formal. In scalar notation
\eqref{torheat} says
\[
 \partial_{E_2} F_{j+1}=
 -\frac{(h-2j)(h-2j-1)}{24}F_j.
\]
For example $F_1=-h(h-1)E_2/24$, giving
$[P^{-2}]Z=h(h-1)\sum_{n\ge1}\sigma_1(n)q^n$.
The point of the normalization is to retain the constant terms of
homogeneous forms before dividing two series. The derivative
acts on those forms before any evaluation at $q=0$.

In the conventions of \cite[(3.7), (3.12)--(3.14)]{ddr} this is
the case $M=2$. For the gauge-theoretic relations see
\cite[(2.36)]{billo1} and \cite[(1.9), (2.9)]{billo}. For a
semiclassical analysis by null-vector decoupling see \cite{ktt}
and the all-orders proof of quasimodularity in that limit
in \cite[\S3, (3.38)]{ktt2}.
Finite quotients at special weights were studied by Beccaria and
Macorini \cite{bm} and Nemkov \cite[(35)--(36)]{nem}.
The cases $(c,h)=(-2,3),(1,4)$ occur at $(m,N)=(2,1),(1,2)$
in the construction below.

\subsection{A discrete family of primary fields}

Take integers $m,N\ge1$ and set
\[
 \gamma=\sqrt{2m},\quad Q_0=\gamma/2-1/\gamma,\quad
 \beta=-N\gamma,\qquad h=\beta^2/2-Q_0\beta=mN(N+1)-N .
\]
Use Heisenberg modes $[a_i,a_j]=i\,\delta_{i+j,0}$, with positive
modes killing the Fock vacuum and $a_0$ acting by the momentum
$\lambda=P+Q_0$. With negative modes ordered to the left, put
\[
 L_n=\frac12\sum_{j\in\ZZ}:a_{n-j}a_j:-(n+1)Q_0 a_n.
\]
The brackets give central charge $1-12Q_0^2$ and weight
$\lambda^2/2-Q_0\lambda=\Delta$. For generic $P$ this is the Verma
module. On a fixed level the products of negative Virasoro modes
on the vacuum have leading monomials given by the corresponding
products of negative oscillators times $\lambda$ to the length
of the product. Indeed, in the row of a word of length $r$ only
the matching oscillator monomial has degree $r$ in $\lambda$,
with leading coefficient one. Only the diagonal contributes to the
top degree of the determinant, so the change of basis is invertible
at generic $P$ on each level.

Write $S_u$ for the shift of momentum by $u$ and define
\[
 V_u(x)=S_u x^{u a_0}
 \exp\left(\sum_{n\ge1}\frac{u a_{-n}}n x^n\right)
 \exp\left(-\sum_{n\ge1}\frac{u a_n}n x^{-n}\right).
\]
These are the standard free-field operators
\cite[\S2]{rw}. In our conventions,
$[a_j,V_u(x)]=u x^j V_u(x)$ and
\[
 [L_n,V_u(x)]=(x^{n+1}\partial_x+(n+1)
                  (u^2/2-Q_0u)x^n)V_u(x).
\]
Indeed moving the current $\sum a_j y^{-j-1}$ through the vertex
gives the contraction $u/(y-x)$. In half its normal square the
double contraction is $u^2/2$ and the simple-pole coefficient
is $\partial_x V_u$ by differentiating the two exponentials and
the zero mode. Differentiating the current adds $-Q_0u$ to the
double-pole coefficient. Taking the mode gives the formula.

Fateev et al.\ \cite[(3.22), (3.30)]{flno} gave theta-function integrals
for special four-point sphere blocks and proposed a relation between
sphere and torus correlation functions. Mironov, Morozov and Shakirov
\cite[(4), (6)--(7)]{mms} checked a theta-function integral through level
two for examples in this family of torus blocks. Ghosal et al.\
\cite[Theorems 6.4--6.5, (6.11)]{grss} proved the corresponding integral
representation in a range of parameters with $c>25$. Here integer exponents
allow local residues. The weight of $V_\gamma$ is one.
Take the simultaneous residue
at $x_1=\dots=x_N=y$ of
\begin{equation}\label{field}
 V_\gamma(x_1)\cdots V_\gamma(x_N)V_\beta(y)
 \,\dd x_1\cdots\dd x_N .
\end{equation}
The product has total charge zero. In each matrix element
commuting the vertices gives the pair factors
$(x_i-x_j)^{2m}$ and $(x_i-y)^{-2mN}$. The zero-mode factor
$\prod_i (x_i/y)^{\gamma\lambda}$ is single-valued near the
diagonal, so only the divisors $x_i=y$ can carry poles there.
With $y\ne0$ and $t_i=x_i-y$, these entries belong locally to
power series in the $t_i$ with the product $\prod t_i$ inverted.
The residues therefore commute. The product commutator, initially
computed for $|x_1|>\cdots>|x_N|>|y|$, extends to this neighborhood
by the same formula, since the two regions overlap.
The Ward action at each $x_i$ is a total derivative and its
residue vanishes. Differentiation
in $y$ commutes with these residues, including the moving-center
terms. Indeed the contribution from differentiating $t_i^k$
is $-k t_i^{k-1}$, with zero residue. Hence the result is a
primary of weight $h$. At $y=1$ its commutators with $L_k$
and $L_0$ imply \eqref{ward}, using $L_k^*=L_{-k}$.

At generic $P$ transport the contravariant form from the Verma
module to the Fock space. Once the vacuum matrix element at $1$
is nonzero, division by it gives the normalized functional.
The corresponding operator on each level, after projection to
that level, has matrix $G_n^{-1}\rho_n$ because the pairing
matrix is $G_n$. Thus its trace gives the coefficient of $T$.

\subsection{The trace and its top coefficient}
Define the even series $f$ by
\[
 f(w,q)=\frac{2\sinh(w/2)}{w}
 \prod_{n\ge1}\frac{(1-q^n e^w)(1-q^n e^{-w})}{(1-q^n)^2},
 \qquad f(0,q)=1.
\]
At $y=1$ put $x_i=e^{w_i}$ and $D=2mN$. Write
$\mathcal V(w)=\prod_{i<j}(w_i-w_j)$ and define the polynomial
\begin{equation}\label{res}
 R(P,q)=
 [w_1^{D-1}\cdots w_N^{D-1}]\,
 \mathcal V(w)^{2m} e^{\gamma P\sum_i w_i}
 \prod_i f(w_i,q)^{-D}
 \prod_{i<j} f(w_i-w_j,q)^{2m}.
\end{equation}
Then $Z(P,q)=R(P,q)/R(P,0)$.

Indeed for charges $u_i$ in the displayed order, including the
last one $\beta$ at $1$, the zero modes contribute
$\prod_i x_i^{u_i\lambda}$ after extracting
$\prod_{i<j}(x_i-x_j)^{u_i u_j}$ from the pairwise contractions.
In logarithmic coordinates the latter product contributes an
extra monomial $x_i^{-u_i^2/2}$ at each point, since
$x_i-x_j=(x_ix_j)^{1/2}2\sinh((w_i-w_j)/2)$ and
$\sum_{j\ne i}u_i u_j=-u_i^2$.
Including $\dd x_i$ gives exponent
$\gamma\lambda-\gamma^2/2+1=\gamma P$ at a screening point.
After the vacuum contractions the normalized oscillator trace
of a normally ordered exponential is
\[
 \prod_{n\ge1}\exp\left(
 -\frac{q^n}{n(1-q^n)}\sum_{i,j}u_i u_j(x_i/x_j)^n
 \right).
\]
This follows by expanding each creation and annihilation
exponential and summing diagonal monomial entries, equivalently
using $(1-t)\sum_{r\ge k}\binom rk t^r=t^k/(1-t)^k$.
Combining diagonal and off-diagonal terms by $\sum u_i=0$
gives the infinite products in \eqref{res}. The computation can be
done at each finite $q$-order after taking the vacuum contractions,
so neither trace nor specialization requires analytic continuation
of an infinite integral. The constant term in $q$ is precisely
the vacuum matrix element.

The maximal degree in $P$ is at most
$N(D-1)-mN(N-1)=h$. Its coefficient $A_0$ comes from replacing
all $f$ by one and is independent of $q$. We compute the whole
cusp polynomial at once. Write $L=\gamma P$ and
$\mathcal V(t)^{2m}=\sum_r c_r t^r$. Returning to the vacuum
matrix element in the coordinates $t_i=x_i-1$ gives
\begin{equation}\label{binom}
 R(P,0)=\sum_r c_r\prod_{i=1}^N
 \binom{L+m-1}{D-1-r_i}.
\end{equation}
Indeed $\gamma\lambda=L+m-1$ and the original pair factors
are $\mathcal V(t)^{2m}\prod t_i^{-D}$. All lower indices
in \eqref{binom} are positive, since $r_i\le2m(N-1)$.
For integers $L\ge mN$ the same sum is
$(-1)^{m\binom N2}M_N(L-mN,mN+m-1,m)$ in the notation
of the Morris integral \cite[(1.17)--(1.18)]{fw}. Indeed, on the
unit circles,
$\mathcal V(t)^{2m}\prod_i t_i^{-m(N-1)}
=(-1)^{m\binom N2}|\mathcal V(t)|^{2m}$.
The remaining constant-term factors are
$(1+t_i)^{L-mN}(1+t_i^{-1})^{mN+m-1}$.
We give a direct proof of the factorization.

At $L=mN$ a nonzero term requires $r_i\ge m(N-1)$ for every $i$.
Since $\sum r_i=mN(N-1)$, equality holds throughout and every
binomial coefficient is one. The corresponding $c_r$ is nonzero.
Up to the sign $(-1)^{m\binom N2}$ it is the mean of
$|\mathcal V|^{2m}$ over the product of $N$ unit circles,
by extracting the constant term.

At $L=j$, $0\le j<mN$, a binomial factor can be nonzero only
for $r_i\ge m(2N-1)-j$. If $k$ indices meet this bound, their
exponents sum to at most $mk(2N-k-1)$ by counting the pairs
meeting the chosen indices. Hence $k\le\lfloor j/m\rfloor$.
This gives a zero of order at least $N-\lfloor j/m\rfloor$.
Simultaneously negating the $w_i$ in \eqref{res} shows that
$R(-P,q)=(-1)^hR(P,q)$. Thus the negative values occur as well.
The multiplicities just obtained sum to
\[
 N+2\sum_{j=1}^{mN-1}(N-\lfloor j/m\rfloor)=mN(N+1)-N=h .
\]
Since $R(P,0)$ is nonzero and has degree at most $h$, we have
$A_0\ne0$. The roots of $R(P,0)$ in $L$ form the multiset
\begin{equation}\label{stair}
 \bigsqcup_{\ell=1}^N\{1-m\ell,\ldots,m\ell-1\}.
\end{equation}

\subsection{The modular derivative}
The product gives
\[
 \log f(w,q)=\sum_{r\ge1}
 \frac{B_{2r}}{2r\,(2r)!}E_{2r}(q)w^{2r},
\]
by the elementary expansion of $\log(2\sinh(w/2)/w)$ and the
Lambert series for Eisenstein series. Here $B_{2r}$ are Bernoulli
numbers. For $r\ge2$, $E_{2r}\in\CC[E_4,E_6]$. Each factor of
$w^{2r}$ here carries weight $2r$, so $R/A_0$ is monic of degree $h$ in $P$ and its
coefficient at $P^{h-2j}$ is homogeneous of weight $2j$.
Only these powers occur because $f$ is even. Differentiating the integrand
in \eqref{res} with respect to $E_2$ multiplies it by
\[
 \frac{2m}{24}\left(
 \sum_{i<j}(w_i-w_j)^2-N\sum_i w_i^2\right)
 =-\frac{\gamma^2}{24}\left(\sum_i w_i\right)^2 .
\]
This proves \eqref{torheat} for $\mathcal F=R/A_0$ at each
pair $(m,N)$. No division by a quasimodular form is needed.

\subsection{Polynomial continuation}
For each $n$, the Laurent coefficients at $P=\infty$ of
$[q^n]Z(P,q)$ are polynomials in $c,h$. To see this use the
ordinary inverse Gram matrix definition. The entries of the
primary field between two Virasoro descendants are polynomial
by the Ward identities, and the Gram determinant as a polynomial
in $\Delta$ has nonzero constant leading coefficient independent
of $c$ by the Kac determinant formula \cite[(1.10)]{yan}. Hence expansion at infinity
and the substitution $\Delta=P^2/2+(c-1)/24$ introduce no
parameter denominators. Equivalently the leading determinant
coefficient follows by scaling the nonzero modes by
$(2\Delta)^{-1/2}$ and taking their oscillator limit on the fixed
level. Indeed in the limit the Gram matrix in the partition basis
is diagonal with entries $\prod_{k\ge1}k^{m_k}m_k!$, where $m_k$
counts the parts $k$. The pairs of values $(c,h)$ used above are Zariski dense since
there are infinitely many distinct $c$ and at each of them
infinitely many distinct $h$.

Consequently $[P^0]Z=1$ and $[P^k]Z=0$ for every $k>0$.
For each $j$, take the finite-dimensional space of mixed
quasimodular forms of weight at most $2j$ and choose finitely many
Fourier coefficient functionals that determine its elements.
Reconstruct a member from an independent basis of these
functionals applied to $[P^{-2j}]Z$. Its coordinates are
polynomial in $c,h$. All remaining Fourier coefficients agree by
density, proving membership at every $c,h$. Take the homogeneous
part of weight $2j$ as $F_j$. On the screened family this is
exactly the coefficient of $R/A_0$, because dividing by the
constant-term series in \eqref{norm} adds only lower weights.
Both \eqref{norm} after multiplication by its denominator and
\eqref{torheat} now hold by polynomial continuation. The same
argument about top weights gives uniqueness. A product of
homogeneous terms of weights $2j_i$ has weight $2\sum j_i$,
so taking the logarithm gives the claimed pure weights.
Dividing \eqref{torheat} by $\mathcal F$ gives the equation for $G$.

\section{The cusp polynomial and its generating function}\label{sec:torcusp}

For the rest of the paper use the parameters
\[
 t=b^2\ne0,\quad Q=b+b^{-1},\quad c=1+6Q^2,\qquad
 d=Q^2/4,\quad\Delta=d-A^2 .
\]
Every complex central charge occurs.
The conventions of Section~\ref{sec:torus} give
$Q_0^2=-Q^2/2$ and $P^2=-2A^2$. Write $E=E_2(\tau)$, $q=e^{2\pi i\tau}$
and put
\begin{equation}\label{Anorm}
 \Ftor(A,q)=A^h\sum_{j\ge0}(-2)^{-j}F_j(q) A^{-2j},\quad
 Z=\frac{\Ftor(A,q)}{\Ftor(A,0)},\quad
 \partial_E\Ftor=\frac1{48}\partial_A^2\Ftor .
\end{equation}
For any $h$ we interpret $A^h$ formally and use the Borel
transform $\mathfrak B(A^{-n})=\xi^{n-1}/(n-1)!$ for $n\ge1$.
This collects the constants of all the $F_j$ in a single series.
Let $\rho_\pm$ be the roots of $x^2-Qx+h=0$.
\begin{theorem}\label{torcusp}
The logarithmic derivative of the monic lift at the cusp satisfies
\begin{equation}\label{torC}
 \mathfrak B\big(\partial_A\log\Ftor(A,0)\big)=
 \frac{\sinh(\rho_+\xi/4)\sinh(\rho_-\xi/4)}
      {\sinh(b\xi/4)\sinh(\xi/(4b))}.
\end{equation}
\end{theorem}
\begin{proof}
For a polynomial, the transform of the logarithmic derivative
is the sum of $e^{r\xi}$ over all roots $r$ with multiplicity.
On the screened family take $b=i\sqrt m$. Then $Q=i(m-1)/\sqrt m$,
$\rho_+=i(m(N+1)-1)/\sqrt m$ and $\rho_-=-iN\sqrt m$.
Setting $A=iP/\sqrt2$, the root $L=j$ corresponds to
$A=ij/(2\sqrt m)$. With $w=i\xi/(4\sqrt m)$, \eqref{stair} gives
\[
 \sum_{\ell=1}^N\sum_{j=1-m\ell}^{m\ell-1}e^{2jw}
 =\sum_{\ell=1}^N\frac{\sinh((2m\ell-1)w)}{\sinh w}
 =\frac{\sinh(mNw)\sinh((m(N+1)-1)w)}{\sinh(mw)\sinh w},
\]
which is precisely \eqref{torC}. Both sides have Taylor coefficients
polynomial in $c,h$. On the left this follows from Theorem~\ref{main}.
On the right, divide each hyperbolic sine by its argument, leaving
the overall factor $h$. The remaining symmetric polynomials in
$\rho_+^2,\rho_-^2$ and in $b^2,b^{-2}$ depend only on
$Q^2,h$. The same density argument proves the identity.
\end{proof}

There is a useful comparison with the perturbative factor
of the $\mathcal N=2^*$ theory. In the Barnes integral of
\cite[(2.3), (2.15)--(2.16)]{billo1}, take deformation parameters
$b,b^{-1}$ and shifted mass $\rho_+$. Removing the common
exponential in the integral leaves the factor
\[
 U(w)=\frac{1-e^{-\rho_+w}}{(1-e^{-bw})(1-e^{-w/b})}.
\]
The right side of \eqref{torC} is $U(\xi/2)+U(-\xi/2)$, since
$Q-\rho_+=\rho_-$. Thus the function itself is already implicit
in the one-loop formula. The argument above obtains it directly
from the normalized Verma trace, without a gauge-theory input.
At the special points studied in \cite[(1.3), (5.3), (5.8)]{bm},
the perturbative factor and the instanton denominator already
involve the same roots. See also \cite[(73) and p.~23]{nem}.

\section{Proof of Theorem~\ref{classification}}\label{sec:poles}

\subsection{The residue formula and a bound on orders}
We use the generic one-point elliptic recursion as a known
result \cite[\S3, (8)--(9)]{hjs}, also derived in
\cite[\S1, (1.22)]{fl}. We write it in the product form
of \cite[(7)--(10)]{nem}. Put
$\alpha_{rs}=(rb+s/b)/2$, $\delta_{rs}=Q^2/4-\alpha_{rs}^2$.
At generic $t$,
\begin{align}
 H_N(\Delta)&=\sum_{r,s\ge1,\ rs\le N}
 \frac{B_{rs}(t,h)}{\Delta-\delta_{rs}}\,
 H_{N-rs}(\delta_{r,-s}), \quad N>0,\qquad H_0=1, \label{nr}\\
 B_{rs}(t,h)&=\frac{\alpha_{rs}}{Q}
 \prod_{i=0}^{r-1}\prod_{j=0}^{s-1}
 \frac{(h-\delta_{2i+1,2j+1})(h-\delta_{2i+1,-2j-1})}
      {\delta'_{2i+1,2j+1}\delta_{2i+1,-2j-1}}, \label{nrprod}
\end{align}
where $\delta'_{11}=1$ and otherwise $\delta'=\delta$.
The equations hold as rational identities. At a fixed level
one need only exclude $t=0$ and finitely many rational values of $t$.
The point
$\delta_{r,-s}$ is distinct from every positive-label
$\delta_{R,S}$ at generic $t$.

To check the normalization, write $\ell_{mn}=mb+n/b$ for
integer indices $m,n$. Pairing opposite factors in the fusion
polynomial \cite[(8)]{hjs} gives the numerator in
\eqref{nrprod}. The two denominator factors before priming are
\[
 \delta_{2i+1,2j+1}=\ell_{-i,-j}\ell_{i+1,j+1},\qquad
 \delta_{2i+1,-2j-1}=\ell_{-i,j+1}\ell_{i+1,-j}.
\]
The product runs over the rectangle $[1-r,r]\times[1-s,s]$.
Priming omits $(0,0),(1,1)$. The prefactor
$\ell_{rs}/(2\ell_{11})$ changes the second omission to
$(r,s)$ and gives the $1/2$ in
\mbox{\cite[p.~6]{hjs}}. For the norm formula see also
\cite[Theorem 1.2]{yan}. In particular
$B_{11}=h(h-1)/2$, and every numerator contains the same
factors $h,h-1$. The conclusion for $h=0,1$ continues to
all central charges.
At each fixed $N$, $H_N$ is regular in $t\ne0$ at generic
$\Delta$ by the Gram formula. Thus any monic product of pole
factors clearing its denominator at generic $t$ also clears it
after specialization if the factors extend regularly. Indeed,
for $N>0$ one has $H_N=O(\Delta^{-1})$ at infinity.
Multiplication by a clearing product of degree $l$ gives a
polynomial of degree less than $l$. Its coefficients are regular
by interpolation at $l$ fixed points outside the limiting Kac
values of levels up to $N$. This also applies along a regular
deformation $h=h(t)$.

Suppose the pole set at a fixed $t_0$ is finite. If
$t_0\notin-\mathbb Q_{>0}$, every given $\delta$ arises from
only finitely many positive pairs $(r,s)$, since
$(rt_0+s)^2$ is fixed. For nonreal or real irrational $t_0$,
either sign gives at most one pair, and for positive rational
$t_0$ the two indices are bounded. Thus the product
$\prod_{rs\le N}(\Delta-\delta_{rs})$ bounds the order at
each such $\delta$ independently of $N$. The $H_N$ therefore
have a common denominator.

Now take $t_0=-u/v$ in lowest terms. By symmetry arrange $v>1$
if $u\ne v$, by replacing $t$ with $1/t$. Here
\[
 \delta_{rs}(t_0)=\frac{(ur-vs)^2-(u-v)^2}{4uv}.
\]
For $L$ a sufficiently large positive multiple of $u$,
the value $\delta_{1,L}$ occurs only once among $rs\le L$.
Indeed $|ur-vs|=|u-vL|$ gives either
$(r,s)=(1+kv,L+ku)$ or $(kv-1,ku-L)$.
In the first case $k\ge0$ and only $k=0$ works. In the second,
$k\ge L/u+1$, so $r\ge vL/u+v-1$, $s\ge u$ and
$rs\ge vL+u(v-1)>L$. The denominator of $B_{1,L}$
has no zero at $t_0$, since $v>1$ and
$|u-vl|=|u-v|$ with odd $l\ne1$ would imply
$u/v=(l+1)/2\in\ZZ$.
Also $\alpha_{1,L}(t_0)\ne0$ since $L>u/v$.
The $\delta_{1,L}(t_0)$ are pairwise distinct for large $L$.
For large $L$ the pole is absent by hypothesis. Since it
is isolated among the possible poles of $H_L$, its residue
specializes to $B_{1,L}(t_0,h)=0$. Hence $h=\delta_{1,\pm(2j+1)}(t_0)$ for
some $j\ge0$. Use $h(t)=\delta_{1,\pm(2j+1)}(t)$.
Now \eqref{nrprod} kills every outer summand with $s>j$ at
generic $t$. With $s$ bounded, any given $\delta$ has boundedly
many labels at $t_0$. The interpolation argument again applies.

For $u=v=1$ the value $\delta_{1,L}$ occurs twice for $L\ge2$,
only at $(1,L)$ and $(L,1)$. Multiply $H_L$ by both factors
and evaluate at $\Delta=\delta_{1,L}$ before specialization.
The value is $(\delta_{1,L}-\delta_{L,1}) B_{1,L}$.
Its limit is the double-pole coefficient of the specialization,
by interpolation after clearing the other factors (which are
nonzero there).
At $t_0=-1$ the difference has a simple zero and
$\alpha_{1,L}/Q=(t+L)/(2(t+1))$ has a simple pole.
All remaining denominator
factors in \eqref{nrprod} are nonzero there. The absence of the
pole therefore forces the same conclusion about $h$, and the
same one-sided truncation bounds the multiplicities.

\subsection{Necessity from the cusp value}
Let $D$ be a monic common denominator of degree $l$ in
$\Delta$. Then $(-A^{-2})^l D(d-A^2)$ is a polynomial in
$A^{-2}$ of degree \emph{at most} $l$, with constant term one.
Its product with $Z$ also has degree at most $l$, since each
$H_N$ is bounded at infinity. At order $A^{-2j}$ only the
constant term of this multiplier contributes to weight $2j$.
By \eqref{Anorm}, $F_j=0$ for $j>l$. Let $J$ be the last
index for which $F_J\ne0$. Comparing the coefficient of
$A^{h-2J-2}$ in the heat equation gives
$(h-2J)(h-2J-1)=0$. Thus $h$ is a nonnegative integer,
$J=\lfloor h/2\rfloor$ and $\Ftor$ is a polynomial in $A$
of degree $h$.

The Borel transform of the logarithmic derivative of the cusp
polynomial is entire. It is a sum of $e^{r\xi}$ over its roots $r$,
with multiplicity. By Theorem~\ref{torcusp} the quotient on the right
of \eqref{torC} must therefore extend to an entire function.
Recall that $\rho_++\rho_-=Q$ and $\rho_+\rho_-=h$.
For $h\ge2$ neither numerator factor is identically zero.
Cancellation at the first zero of each denominator factor
requires that some $\rho$ be an integral multiple of $b$ and
some $\rho$ an integral multiple of $b^{-1}$.

If the two cancellations can use different numerator factors,
write $\rho_+=M b$, $\rho_-=M'/b$ with $M,M'\in\ZZ$.
Then $(M-1)t+(M'-1)=0$ and $MM'=h\ge2$. Neither integer can
be one, and $M-1,M'-1$ have the same sign. Thus $t=-u/v$
and $M=1-kv$, $M'=1-ku$ for coprime positive $u,v$ and some
nonzero $k\in\ZZ$, giving the first family.

Otherwise a single nonzero $\rho$ is an integral multiple of
both $b$ and $b^{-1}$, so $t$ is rational. If $t=u/v>0$,
take $b=u/\sqrt{uv}$. Then $\rho=k\sqrt{uv}$ with
$k\in\ZZ\setminus\{0\}$ and
$h=\rho(Q-\rho)=1-(ku-1)(kv-1)\le1$. For $t=-u/v$ choose
$b=iu/\sqrt{uv}$. Then $\rho=-ik\sqrt{uv}$ and
$h=k^2uv+k(u-v)$, giving the second family.

\subsection{Sufficiency through collisions}
Fix $t_0=-u/v$ and $h\ge2$ in \eqref{nem}. Take $t$ near $t_0$
with $h$ held fixed. Define $W_0>0$ by
\[
 W_0^2=(u-v)^2+4uvh .
\]
Thus $W_0$ is the absolute value of $2kuv-u-v$ or $2kuv+u-v$.
Call $(r,s)$ large if $|ur-vs|>W_0$. At such a label the rational function
$B_{rs}$ vanishes at $t_0$,
\begin{equation}\label{kill}
 B_{rs}(t,h)=O(t-t_0).
\end{equation}
To see this, suppose $ur-vs>W_0$, interchanging the axes if
necessary. At a fixed $j$, $0\le j<s$, count the vanishing
numerator factors of \eqref{nrprod} using signed odd integers $l$,
$|l|<2r$. Each such factor corresponds to
\[
 u l=(2j+1)v\pm W_0 .
\]
Indeed a negative $l$ encodes the negative second index,
using $\delta_{-r,s}=\delta_{r,-s}$. The size bound follows from
$|(2j+1)v\pm W_0|\le(2s-1)v+W_0<2ur$.
An odd $l$ exists exactly when $(2j+1)v\pm W_0\equiv u\pmod{2u}$.
Since $W_0\equiv u\pm v\pmod{2u}$, these congruences reduce to
$2jv\equiv0$ and $2(j+1)v\equiv0\pmod{2u}$ in some order.
By coprimality, $j\equiv0,-1\pmod u$, respectively.
There are $1+\lfloor(s-1)/u\rfloor+\lfloor s/u\rfloor$
vanishing numerator factors, each contributing at least one to
the order. When $u=1$ the two congruences coincide but the two
signs give distinct factors since $W_0>0$.
A numerator factor that vanishes here cannot be identically
zero in $t$. The only constant values of $\delta_{kl}$ for odd $k,l$ are $0$
and $1$, both excluded by $h\ge2$.
For $u\ne v$ the same count with $|u-v|<W_0$ in place of $W_0$ gives
all denominator zeros before removing $\delta_{11}$. Each
remaining zero is simple, since
\[
 \delta_{kl}(t)=-\frac{((k-1)t+l-1)((k+1)t+l+1)}{4t}
\]
and the two factors cannot both vanish for $t_0\ne-1$.
The prefactor is regular.
For $u=v=1$ the diagonal denominator zeros with $i=j>0$ are
double, giving $2(s-1)$ in total. The prefactor has a simple
pole. Both cases give \eqref{kill}.

We claim inductively that for every large label the corresponding
residue of $H_N$ at generic $t$ is $O(t-t_0)$ at every level.
Indeed, to use \eqref{nr}, evaluate the lower coefficient at
$\delta_{r,-s}(t)$. A label $(R,S)$ colliding with this argument
has
\[
 |uR-vS|=ur+vs>W_0 .
\]
Moreover $\delta_{r,-s}-\delta_{R,S}$ has a simple zero there,
since the two linear factors of $(rt-s)^2-(Rt+S)^2$
cannot vanish together and neither is identically zero.
Every colliding term is bounded by induction. The sum of the
other terms is bounded too. Subtract all colliding fractions
from the lower coefficient. At generic $\Delta$ the subtracted
terms tend to zero, so the remainder is regular there. Multiply
by the remaining denominators and interpolate at fixed points
avoiding all limiting Kac values through that level. None of the
remaining denominators vanishes at the argument. This proves the induction
using \eqref{kill}, starting with $H_0=1$.

Dropping the large-label terms now leaves the limit at generic
$\Delta$ unchanged. The sum that remains is cleared by the
product of $\Delta-\delta_{rs}$ over $rs\le N$ with
$|ur-vs|\le W_0$. Interpolation applies to this sum even when
individual residues diverge. Thus all specialized poles lie
in the finite set of values with $|ur-vs|\le W_0$.

\subsection{The exact degree}
Finiteness gives the polynomial lift of degree $h$ proved above.
If $a\ne0$ were a common root of all $[q^n]\Ftor(A,q)$,
we would have $\sum_{j=0}^J (-2)^{-j}a^{h-2j}F_j=0$.
Its weight-zero part is $a^h$, a contradiction by the direct
grading of quasimodular forms. At $A=0$ the common multiplicity
is exactly $\epsilon=h-2J$, since $F_J\ne0$. After dividing
by $A^\epsilon$, the cusp polynomial and all numerator
coefficients therefore have no common factor in
$\CC[A^2]=\CC[\Delta]$. The identity at infinity in \eqref{Anorm} is now an
identity of rational functions at each level. Thus the least
denominator has degree $J$ in $\Delta$. This proves Theorem~\ref{classification}.

\section{Multiplicities and the modular transform}\label{sec:kernel}

\subsection{The pole factors}
We make Nemkov's Observations 4--6 \cite{nem} precise for torus
Verma blocks. With $d=Q^2/4$, $J=\lfloor h/2\rfloor$ and
$\epsilon=h-2J$, the monic least denominator $D$ satisfies
\begin{equation}\label{cuspD}
 \Ftor(A,0)=(-1)^J A^\epsilon D(d-A^2).
\end{equation}
For $h=0,1$ we have $D=1$. Otherwise $W_0\equiv u+v\pmod2$, so
$a_\pm=(W_0\pm(u-v))/2$ are integers. Define $n_m$ by
\begin{equation}\label{weights}
 \frac{(z^{a_+}-z^{-a_+})(z^{a_-}-z^{-a_-})}
      {(z^u-z^{-u})(z^v-z^{-v})}
       =\sum_{m\in\ZZ}n_m z^{2m}.
\end{equation}
Then
\begin{equation}\label{denpoly}
 D(\Delta)=(\Delta-d)^{\lfloor n_0/2\rfloor}
 \prod_{m>0}(\Delta-d-m^2/(4uv))^{n_m}.
\end{equation}
Indeed, take $b=iu/\sqrt{uv}$ and
$\rho_\pm=\pm ia_\pm/\sqrt{uv}$ in \eqref{torC}, and put
$z=\exp(i\xi/(4\sqrt{uv}))$. The left side of \eqref{weights}
has no poles on $\CC^\times$ because \eqref{torC} is entire
in these cases. By the same parity condition the quotient is
invariant under
$z\mapsto-z$ and $z\mapsto z^{-1}$. Linear independence of
exponentials identifies $n_m$ with the multiplicity of the root
$i m/(2\sqrt{uv})$ of $\Ftor(A,0)$. This proves \eqref{denpoly}.
For example, at $c=1$ and $h=9$ we recover the entry
$0,1,1,2$ of \cite[Appendix A]{bm}, which gives
$D(\Delta)=\Delta(\Delta-1/4)^2(\Delta-1)$ in our variable.
There are three distinct pole locations and the degree is four.

At every $\Delta$ off the poles, the block $Z$ is a
quasimodular form of mixed weight at most $2J$ with nonzero
top component. Indeed, after the common power of $A$ is
cancelled, only the last term can contribute at weight $2J$.
The
coefficient of $A^\epsilon$ in the lift has a nonzero $E^J$
term with coefficient $h!/(48^J J!\,\epsilon!)$ by the heat
equation. Quasimodularity gives convergence for $|q|<1$.
Le Floch \cite[Theorem~1.1, (1.11)]{lf} proves convergence for
$c\notin[25,\infty)$ at generic parameters. In \eqref{nem} both
$\rho_\pm$ lie in $b\ZZ+b^{-1}\ZZ$, outside that generic range
in the conventions of \cite[(1.2), (2.3)]{fl}.

\subsection{Finite reconstruction}\label{sec:construct}
For a finite-pole block set
\begin{equation}\label{modpol}
 \mathcal G(A,q)=\exp\!\left(-\frac{E}{48}\partial_A^2\right)\Ftor(A,q)
       =\sum_{j=0}^J g_j(q) A^{h-2j}.
\end{equation}
The exponential is a finite sum. Equation~\eqref{Anorm} implies
$\partial_E \mathcal G=0$, so $g_j$ is an ordinary modular form of
weight $2j$ on $\mathrm{SL}_2(\ZZ)$. Bill\`o et al.\ \cite[\S2.1]{billo}
observed that one- and two-instanton data first enter the
reconstruction at weights 12 and 24, respectively. See also
\cite[\S3.3]{ddr}. Here the finite degree of the lift turns this
count into a bound for the entire block.

\begin{corollary}\label{depth}
For each finite-pole pair $c,h$, the rational functions
$H_n(\Delta)$ with $1\le n\le\lfloor h/12\rfloor$ suffice
to recover $Z$ at every level by modular interpolation.
\end{corollary}
\begin{proof}
The constant terms follow from \eqref{cuspD}--\eqref{denpoly}
and \eqref{modpol}.
Through any given level, multiplication by $\Ftor(A,0)$ and
then \eqref{modpol} compute the expansion of $\mathcal G$ to that level.
A nonzero modular form of weight $2j$ vanishes at the cusp to
order at most $\lfloor j/6\rfloor$, by the valence formula
\cite[Proposition 2]{zag}.
Since $\lfloor J/6\rfloor=\lfloor h/12\rfloor$, these data
determine every $g_j$ in the polynomial ring $\CC[E_4,E_6]$.
Inverting \eqref{modpol} recovers the lift.
\end{proof}

The cutoff is an interpolation bound. The individual poles
need not all be visible by that level. For example, the case
$c=1$, $h=9$ needs no positive levels.
Using $\Ftor(A,0)=A^3(A^2+1/4)^2(A^2+1)$ gives
\[
 \mathcal G(A,q)= A^9-\frac{3}{32}E_4 A^5
         +\frac1{96}E_6 A^3-\frac7{4096}E_4^2 A .
\]
Thus a single polynomial and its first four even derivatives
give the block at every $q$.

\subsection{The modular transform}
Restore the character by writing, for $\Im\tau>0$,
\[
 \mathcal B(x,\tau)=
 \frac{e^{2\pi i\tau x^2}}{\eta(\tau)}
 \frac{\Ftor(ix,q)}{\Ftor(ix,0)},\qquad
 \eta(\tau)=q^{1/24}\prod_{n\ge1}(1-q^n).
\]
Here $\eta$ is the Dedekind eta function, with
$q^{1/24}=e^{\pi i\tau/12}$. The intermediate
weight is $d+x^2$.
\begin{corollary}\label{Storus}
For every finite-pole pair $c,h$ and real $x>0$ away from the poles,
\begin{align}
 \mathcal B(x,-1/\tau)&=2\sqrt2\,\tau^h
 \int_0^\infty\!
 \frac{D(d+y^2)}{D(d+x^2)}
 K_\epsilon(x,y)\,\mathcal B(y,\tau)\,\dd y,\label{Sblock}\\
 K_0(x,y)&=\cos(4\pi xy),\qquad
 K_1(x,y)=-i(y/x)\sin(4\pi xy).\notag
\end{align}
The integrand is taken after cancellation at the zeros of $D$.
\end{corollary}

\begin{proof}
We use the heat equation to obtain a Fourier transform, as in
the S-duality argument of \cite[\S3]{billo}. With
$F(A,\tau)=\Ftor(A,e^{2\pi i\tau})$, homogeneity and
$E_2(-1/\tau)=\tau^2 E_2(\tau)+6\tau/(\pi i)$ give
\[
 F(A,-1/\tau)=\tau^h
 \left.\exp\!\left(\frac{\partial_z^2}{8\pi i\tau}\right)
 F(z,\tau)\right|_{z=A/\tau}.
\]
This is a finite sum by the heat equation. Completing the square
in the Gaussian integral, or taking moments, and using
$\eta(-1/\tau)=\sqrt{-i\tau}\,\eta(\tau)$ yields
\[
 W(x,-1/\tau)=\sqrt2\,\tau^h
 \int_{\mathbb R} e^{-4\pi ixy}W(y,\tau)\,\dd y,
 \qquad
 W(x,\tau)=\frac{e^{2\pi i\tau x^2}}{\eta(\tau)}F(ix,\tau).
\]
We take the analytic square root that is positive on the
positive imaginary $\tau$-axis. Splitting the integral by parity and dividing by
$\Ftor(ix,0)$ proves \eqref{Sblock} by \eqref{cuspD}.
\end{proof}

The polynomial ratio and the two trigonometric functions agree
with \cite[(104)--(105)]{nem} up to the choice of phases.
In \eqref{Sblock} we use
real momenta, measure $\dd y$ and the prefactor $\tau^h$.
With these conventions the factor $-i$ in the odd case is
required already for $h=1$. Indeed the Fourier transform
of $y\,e^{2\pi i\tau y^2}$ introduces the factor $x/\tau$
relative to that of the Gaussian alone. The integral is an identity of blocks.
It does not require a theory with a prescribed continuous spectrum
or imply uniqueness of a kernel.

\section{The first level of each pole order}\label{sec:first}

A collision of two Kac weights need not give a double pole as soon as
both labels occur. For instance, at $t_0=-2/3$ ($c=0$) the labels $(1,1)$ and
$(2,1)$ at levels one and two give the same weight $\Delta=0$. A double pole
first occurs at level five for generic insertions, as Ribault
found on the sphere \cite[(3.19)--(3.24)]{rib}. It occurs there
also for the finite-pole torus block with $h=35$. The next two labels
appear at levels twelve and fifteen, while the next two orders
for generic insertions first appear at levels twelve and twenty-two.

We give a common rule for these thresholds. It applies as well to the
four-point block on the sphere, where Ribault exhibited double poles
and asked how to make the higher poles explicit
\cite[\S3.2, in particular (3.18) and (3.28)]{rib}.
See also \cite[\S1]{imm} for higher Kac zeros and
\cite[\S\S3.1, 3.4]{pol} for a computational treatment by Laurent
expansion. Away from $c=1,25$ the inverse-matrix thresholds are already
implicit in the Feigin--Fuchs description of the Jantzen filtration
\cite[Theorems A and B]{ast}. Indeed along the transverse line of
fixed $c$ the deepest nonzero layer at a level gives the largest
exponent of an elementary divisor of the Gram matrix there.
At $c=1,25$ tangencies can occur. Moreover, the filtration alone
does not tell us which insertions detect the highest order.
We give a direct residue proof including the tangent cases.

\subsection{A common list of thresholds}

At each $\Delta$ take the largest pole order of the coefficients
through level $N$, counting absence as order zero. Thus we measure the exponent in the least
denominator through $N$. On the sphere we use the elliptic series
of \cite[(3.1)--(3.4)]{rib}, with the leading power removed.
One can equally use the ordinary series after removing
its leading power. The coordinate change has an invertible linear
term and the remaining prefactors are units with coefficients
regular in $\Delta$.

Take $t_0=\sigma u/v$ with $\sigma=\pm1$, $u,v$ coprime positive
integers and $U=uv$. A group of coincident labels is indexed by
\[
 p=|ur+\sigma vs|,\qquad
 \Delta_p=\frac{(u+\sigma v)^2-p^2}{4\sigma U},\qquad r,s\ge1.
\]
Let $A$ and $B$ be the unique integers in $[1,U]$ satisfying
\[
 u\mid A,\quad A\equiv\sigma p\pmod v,\qquad
 v\mid B,\quad B\equiv\sigma p\pmod u.
\]
Write $a=\min(A,B)$ and $b_*=\max(A,B)$. For $p>0$ put
\begin{equation}\label{local}
 \begin{split}
 d_{2k-1}&=(k-1)U+a,\qquad
 d_{2k}=(k-1)U+\min(U,a+b_*),\\
 L_j(p)&=d_j(p-\sigma d_j)/U,\qquad k\ge1 .
 \end{split}
\end{equation}
When $\sigma=+1$ stop the list at $j=1+(p-A-B)/U$, the
number of labels. When $p=0$ (necessarily $\sigma=-1$) use
$L_j(0)=j^2U$ instead. Count equal entries with multiplicity.

\begin{theorem}\label{first}
For each of the objects below and every $N\ge0$, the order
at $\Delta_p$ through $N$ is at
most the number of entries $L_j(p)\le N$.
Equality holds in the following cases.
\begin{enumerate}
\item The inverse Verma Gram matrix at level $N$ itself, taking
the maximum over its entries in a PBW basis.
\item The Whittaker norm series, with level-$N$ coefficient
$(G_N^{-1})_{(1^N),(1^N)}$ as in \cite[(1.25)]{yan}.
\item The four-point sphere block for generic external weights,
and the one-point torus block whenever
\begin{equation}\label{nonzero}
 h\notin\mathcal E(t_0):=
 \{\delta_{2i+1,\pm(2j+1)}(t_0):i,j\ge0\}.
\end{equation}
\item For a finite-pole torus block in \eqref{nem}, after
truncating the list at the multiplicity in \eqref{denpoly}.
\end{enumerate}
For arbitrary external weights in either block the bound
still holds. Generic sphere weights need only avoid the zero sets
of the countably many fusion numerators.
\end{theorem}

\subsection{The moving labels}

At generic $t$ all poles are simple. Write $x_i=\delta_{rs}(t)$,
$y_i=\delta_{r,-s}(t)$ and $e_i=rs$ for label $i=(r,s)$.
The two block recursions have the same form \eqref{nr}. Their
residue multipliers have a common inverse norm
\[
 R_i=\tfrac12
 \prod_{\substack{1-r\le m\le r,\ 1-s\le n\le s\\
                  (m,n)\ne(0,0),(r,s)}}(mb+n/b)^{-1}
\]
times the respective fusion numerators, up to nonzero constants
depending on level conventions. For the sphere use
\cite[(3.2)--(3.4)]{rib} with $\beta^2=-t$, cancelling the
omitted factors before specialization.

For clarity, the corresponding matrix statement for
$K_N=G_N^{-1}$ is
\begin{equation}\label{matrixres}
 \mathop{\rm Res}_{\Delta=x_i}K_N
 =R_i E_i K_{N-e_i}(y_i)E_i^{\mathsf T}.
\end{equation}
Here $E_i$ takes descendants to the same descendants of the
singular vector normalized at $L_{-1}^{e_i}$.
Compare \cite[(28)--(31) and Lemma~1]{fqs}. We recall the argument.
The entries of $E_i$ are regular at $t_0$ by
\cite[Corollary~3.2]{ast}. The columns are independent since multiplication by a
nonzero element is injective in the enveloping algebra of the
negative modes, by the PBW filtration. At generic $t$ they span the nullspace by the Kac
determinant, whose order is their number. On this space the first
derivative of the form in $\Delta$ is contravariant, since terms
from differentiating the action pair with a null vector.
It is therefore $G_{N-e_i}(y_i)$ times the derivative of the top
norm, which is $R_i^{-1}$ by \cite[Theorem~1.2]{yan}.
Indeed the parameter there is $-1/t$. Taking its square root
to be $i/b$ produces a factor $(-i)^{4rs-2}=-1$ and reverses
the second index. This reversal contributes another minus sign
from the unpaired row $n=s$, symmetric in $m$ after the endpoint
is removed.
Inverting in a basis starting with these columns gives
\eqref{matrixres}.

Fix a level $N$. For any of the objects $F_N$ multiply by
$\prod_{i\in I}(\Delta-x_i)$, where $I$ consists of the labels at
$\Delta_p$ with $e_i\le N$. The resulting function extends holomorphically near
$(t_0,\Delta_p)$. Indeed, clearing \emph{all} labels gives a
polynomial of bounded degree whose coefficients are regular by
interpolation, as in \S\ref{sec:poles}. Regularity at generic
$\Delta$ follows from the Gram formula, also on the sphere.
Divide back the factors away from the group. We may omit any
label whose residue vanishes identically along a chosen
deformation of the external weights. At any retained label $i$
the value of the product at $\Delta=x_i$ is
\begin{equation}\label{test}
 \big(\mathop{\rm Res}_{\Delta=x_i}F_N\big)
       \prod_{\ell\in I\setminus\{i\}}(x_i-x_\ell).
\end{equation}
Its limit is nonzero exactly when the specialized order equals
$|I|$. For $p>0$ each difference has a simple zero, by comparing
the distinct slopes of $rt+s$ after matching signs. For $p=0$
each has a double zero.

\paragraph{Counting the norm factors.}
For $\sigma=-1$ and $p>0$ the labels have smaller coordinate
$\min(ur,vs)$ in the two progressions $A+iU,B+iU$, $i\ge0$.
For $\sigma=+1$ their coordinates are
$(A+iU,p-A-iU)$ for $0\le i\le(p-A-B)/U$.
Thus in both cases, in order of increasing level, the smaller
coordinates alternate between $a$ and $b_*$ with an increment of
$U$ after each pair, stopping when the labels run out. For the positive sign
this follows by taking the two ends of the finite list successively,
leaving its central label last when the length is odd. A tie requires
$a=b_*=U$, since equality would give a common multiple of $u,v$.

For smaller coordinate $(k-1)U+x$ with $0<x\le U$, the pole
order of $R_i$ in $t$ is $2k-2$ if $x<U$ and $2k-1$ if $x=U$,
except that at $ur=vs=kU$ it is $2k-2$. Indeed we count the
nonzero multiples of $(v,-\sigma u)$ in the rectangle for $R_i$,
omitting $(r,s)$. Multiples of both signs up to $k-1$ occur.
At $x=U$ only the positive endpoint of the smaller coordinate
allows a further multiple. When both coordinates equal $kU$, this
multiple is excluded or lies outside the rectangle.

For $p=0$ there is one label $(kv,ku)$ at $k^2U$. In
\eqref{test} the $k-1$ double zeros cancel precisely the
order $2k-2$ of $R_i$. For $p>0$ take the last label as it
enters. An odd entry alone has $2k-2$ earlier labels. An even
entry with $b_*=U$ has $2k-1$ other labels, including its partner
in case of a tie. These counts match the norm orders, also for a
last unpaired central label. When two labels arrive together, attaining the even order also
settles the preceding odd threshold. The shifted level is zero. Hence the
new order is realized for either block whenever the numerator is
nonzero, and for the matrix since $E_i$ then has one nonzero
column. Before entry there are too few labels.

\paragraph{The delayed even orders.}
Suppose $a<b_*<U$. The $2k$-th label has smaller coordinate
$D=(k-1)U+b_*$ and enters at $e=D(p-\sigma D)/U$.
The norm is one order short. Its shifted point belongs to
$q=p-2\sigma D>0$ with offsets $a,U-b_*$, by reduction modulo
$u,v$. They differ since $A+B=U$ is impossible for internal
offsets. For the positive sign, $q=a+(U-b_*)+(m-2k)U$ where $m$
is the number of original labels. There is a unique first shifted
label, of smaller coordinate $z=\min(a,U-b_*)$. It costs
\[
 e+z(q-\sigma z)/U
   =(D+z)\big(p-\sigma(D+z)\big)/U=L_{2k}(p).
\]
Here $D+z=d_{2k}$. This is strictly before the next original label if there is one,
since $D+z<kU+a$ and for the positive sign $D+z\le p/2$.

Until this level the shifted coefficient is regular at $y_i$,
so \eqref{test} vanishes. At this level only the first shifted
label meets $y_i$, and its norm factor is regular and nonzero
since $z<U$. Its node differs from $y_i$ to first order, by the
same slope test with one signed index. Subtracting this single
pole leaves a regular function by interpolation. Thus the shifted
coefficient supplies the missing order if the shifted
numerator is nonzero. For the matrix the leading term is a
nonzero multiple of $ww^{\mathsf T}$, with $w$ the image of the
shifted singular vector under the injection $E_i$. This also proves the assertion for Whittaker coefficients.
At each threshold the highest pole of $K_N$
has leading matrix proportional to $ww^{\mathsf T}$, where
$w$ is obtained by applying one or two normalized singular-vector
operators. The coefficient of $L_{-1}^N$ in $w$ is one, since
only the longest monomials contribute to that PBW degree. We have thus proved the asserted thresholds through
$N$ in the first three cases of Theorem~\ref{first}. For the
matrix the order cannot decrease with level. Indeed $K_{N+1}L_1^{\mathsf T}=L_{-1}K_N$ by
contravariance, and $L_{-1}$ is a constant injection.

\subsection{Why the finite-pole insertions attain the bounds}

Return to $\sigma=-1$ and \eqref{nem} for these $u,v$.
The cases $h=0,1$ are immediate. For $h\ge2$ put
\[
 H=(W_0-u-v)/2,\quad T=H+u+v,\qquad
 g(d)=\#\{(i,j)\in\ZZ_{\ge0}^2:ui+vj=d\}.
\]
Here $H$ is a positive integer. Expanding \eqref{weights}
at infinity gives $n_p=g(H-p)$ for $p\ge0$, since
$a_+=H+u$, $a_-=H+v$ and neither numerator correction can reach
a nonnegative exponent. By \eqref{denpoly} no coefficient ever exceeds the multiplicity
$\mu_p=g(H-p)$ for $p>0$ or $\mu_0=\lfloor g(H)/2\rfloor$.
In particular multiplicity zero excludes a pole at every level.
It remains to attain the listed thresholds up to these bounds.

For a label with endpoint $w=ur+vs$, a numerator zero in
\eqref{nrprod} at $t_0$ is equivalent to
\begin{equation}\label{deficits}
 w-T=ui+vj,\qquad 0\le i<2r,\quad 0\le j<2s .
\end{equation}
Indeed orient the two signed odd indices so their weighted sum
is $W_0>0$ and subtract it from $(2r-1)u+(2s-1)v$.
Each such representation counts one factor.

Write $g=g(H-p)$ and suppose $g>0$. Choose $A_0,B_0\in[0,U)$, multiples respectively
of $u,v$, congruent to $H-p$ modulo $v,u$, respectively.
Counting representations gives
\[
 T=p+(g-1)U+C+D,\qquad C=A_0+u,\quad D=B_0+v.
\]
By the two expressions for $W_0$ in \S\ref{sec:poles}, $H$ is
congruent to $0$ or $-u$ modulo $v$ and to $0$ or $-v$ modulo $u$.
Hence $C\in\{A,A+u\}$ if $A<U$ and $C\in\{u,U\}$ otherwise,
and likewise for $D$ with $B,v$. We now check the outer label
and, where needed, its first shifted label. For order $j$ the
last endpoint they reach is $w=p+2d_j$ if $p>0$, and $w=2jU$
if $p=0$.

If $a<b_*<U$, then $w<T$ for $j\le g$. For odd $j$ use
$2a<a+b_*\le C+D$, and for even $j$ use
$2\min(U,a+b_*)<U+a+b_*\le U+C+D$. Thus neither numerator
vanishes.

If $A=U$, $B<U$, then $w-T$ is $2B-C-D$ for odd $j$, and
$U-C-D$ for even $j$, less $(g-j)U$ in both cases.
For $C=U$ these are negative. For $C=u$ the number $w-T+u$
is a multiple of $v$ strictly less than $U$. A solution of
\eqref{deficits} would force $v\mid i+1$, which is impossible.
Interchange $u,v$ for the other case.

Finally suppose $A=B=U$, including $p=0$. At $w=p+2kU$ and
$g\ge2k$, $w-T=(2k-g+1)U-C-D$ is negative or equals $U-u-v$.
The latter has no representation in \eqref{deficits}, again
by reduction modulo $v$.

There remains a possible last odd order $g=2k-1$ at a tie,
with $p=dU>0$. Now $w-T=(U-C)+(U-D)$ has exactly one
nonnegative representation, with $i\in\{0,v-1\}$ and
$j\in\{0,u-1\}$. Indeed both indices are smaller than their
periods. Each of the two new labels
\[
 (r,s)=((k+d)v,ku),\quad (kv,(k+d)u)
\]
therefore has precisely one vanishing numerator factor, with
weight $\delta_{2(r-i)-1,-(2(s-j)-1)}(t)$.
The two weights agree at $t_0$ with distinct derivatives, by
the slope test since $W_0>0$. Continue $h(t)$ along the first.
This removes just the first new label from the group at this
cutoff. Its first odd index exceeds the range of every other
label, whose first index is at most $(k+d-1)v$, and distinct
odd factors cannot agree identically by comparison of Laurent
coefficients. The second new label now has a simple numerator
zero. Its residue has order $2k-2$ in $t$, exactly cancelling
the $2k-2$ differences in \eqref{test}. This proves the last
required order and completes the proof of Theorem~\ref{first}.

The largest pole order of this finite-pole block is $\lceil H/U\rceil$. Indeed $g(x)\le1+\lfloor x/U\rfloor$
for $x\ge0$, with equality at multiples of $U$. Take
$p=H-\lfloor(H-1)/U\rfloor U$ and compare with $\mu_0$.

\subsection{Bounded orders and the sharp growth law}

For any one of the objects above let $M(N)$ be its largest
pole order anywhere through level $N$. In contrast to finiteness of the pole set, uniform boundedness
of the orders on the torus admits a short criterion.

\begin{corollary}\label{growth}
If $t_0\notin\mathbb Q$, then $M(N)\le1$. At $t_0=\pm u/v$ the
orders on the torus are uniformly bounded exactly when
$h\in\mathcal E(t_0)$. At the remaining torus insertions and the same rational $t_0$,
the first levels reaching orders $2k-1,2k$ anywhere are
\begin{equation}\label{global}
 ((k-1)u+1)((k-1)v+1),\qquad k((k-1)U+u+v).
\end{equation}
The only exception is $t_0=-1$, where for $k\ge2$ both orders
first occur at $k(k+1)$. The same thresholds hold for the inverse
Gram matrix, the Whittaker series and generic four-point blocks.
In particular, in all these unbounded cases
$-3<M(N)-2\sqrt{N/U}<2$.
\end{corollary}

\begin{proof}
For nonrational $t_0$ the labels are distinct. For a weight
$\delta_{2i+1,\pm(2j+1)}(t_0)$ deform along this weight.
Only labels with $r\le i$ or $s\le j$ remain. At most $2(i+j)$
of them can meet at one point, so interpolation bounds the orders.

It remains to minimize \eqref{local}. For $\sigma=+1$ the smallest
$p$ admitting $l$ labels at fixed offsets is $(l-1)U+A+B$.
For $l=2k-1$ the two factors in $UL_l$ are $(k-1)U+A$ and
$(k-1)U+B$, and for $l=2k$ they are $kU$ and $(k-1)U+A+B$.
Take $A=u$, $B=v$.

For $\sigma=-1$, $p>0$, the odd entry comes from a label with
$r\ge(k-1)v+1$, $s\ge(k-1)u+1$. Equality is attained at
$p=|u-v|$ when $u\ne v$. For even entries, if $A+B<U$ use
$p\ge U-A-B$ and $A+B\ge u+v$. Otherwise use $p\ge1$ and
$U+1\ge u+v$. These give the second bound in \eqref{global},
attained at $p=U-u-v$ when $u,v\ge2$, and at $p=1$ if one
equals one. The list $L_j(0)=j^2U$ cannot improve either bound.
For $u=v=1$ compare it with the tied entries $k(k+p)$ for $p>0$.
For the error estimate write $N_j$ for these first levels.
For $t_0\ne-1$ use $(k-1)^2U<N_{2k-1}$,
$k(k-1)U<N_{2k}\le k(k+1)U$ and $N_{2k+1}\le(k+1)^2U$.
On $N_{2k-1}\le N<N_{2k}$ the error is between $-2$ and $1$,
and on $N_{2k}\le N<N_{2k+1}$ it is between $-2$ and $2$.
For $t_0=-1$ and $k\ge1$ the order is $2k$ from $k(k+1)$
up to but excluding $(k+1)(k+2)<(k+3/2)^2$. The levels zero
and one are immediate.
\end{proof}

\paragraph{Computing at the collision.}
For either elliptic recursion the thresholds prescribe a
denominator in advance. To compute coefficients without dividing
by zero, put $P_N(X)=\prod_{e_i\le N}(X-x_i)$ and
$C_N(X)=P_N(X)H_N(X)$ before specialization. Put $\lambda=t-t_0$
and absorb any level convention into the residue multiplier $B_i$.
Starting with $C_0=1$, compute the $[\lambda^j]$ coefficient of
$C_N$ by summing over $e_i\le N$ the expressions
\[
 [\lambda^{j+\nu_i}]\,
 \frac{\lambda^{\nu_i} B_i}{P_{N-e_i}(y_i)}
 C_{N-e_i}(y_i)\prod_{\ell\ne i,\ e_\ell\le N}(X-x_\ell).
\]
Here $\nu_i$ is the sum of the zero orders of the inverse-norm
denominator and $P_{N-e_i}(y_i)$, using the uncancelled norm
rectangle. Remove these powers before division, so that every
series inverted has a nonzero constant term. This is just
coefficient extraction in the cleared recursion. It terminates
because the level decreases, and regularity of the $C_N$ ensures
that only ordinary Taylor coefficients are needed. At $j=0$
divide by $P_N(X)|_{t_0}$ and reduce. Theorem~\ref{first} specifies
the least denominator in its equality cases through every cutoff,
independently of the calculation.

\section{Finite pole sets on the sphere}\label{sec:sphere}

Nemkov discussed examples on the sphere in \cite[\S4]{nem}.
Beccaria, Fachechi, Macorini and Martina tabulated families with
one and two poles and gave a search method for more
\cite[\S6, Tables 1--4 and Appendix B]{bfmm}. We give a criterion
for any number of poles at the charges in \eqref{nem}.
We work with Verma blocks, with no fusion restriction or
null-vector quotient.

Take $t_0=-u/v$, $U=uv$ as above, and write the four external
weights as
\[
 h_j=\frac{x_j^2-(u-v)^2}{4U},\qquad
 \Lambda=(x_2+x_1,\ x_2-x_1,\ x_3+x_4,\ x_3-x_4).
\]
Count the four entries of $\Lambda$ with multiplicities. For
$(a,d)=(u,v)$ or $(v,u)$ consider the following tests modulo $2d$.
\begin{itemize}
\item If $d\ge2$, both $0$ and $d$ must occur.
\item If $d\ge3$, at least one of $a,-a$ and at least one of
$d+a,d-a$ must occur.
\end{itemize}
These tests are unchanged under sign changes of individual entries.

For integer entries write
$\Lambda_*=(0,u,v,u+v)$, $S_\Lambda(z)=\sum_{\lambda\in\Lambda}
(z^\lambda+z^{-\lambda})$ and put
\[
 J(z)=1+\frac{S_\Lambda(z)-S_{\Lambda_*}(z)}
 {(z^u-z^{-u})(z^v-z^{-v})}.
\]

\begin{theorem}\label{sphere}
At $c=1-6(u-v)^2/(uv)$ the four-point block with arbitrary
complex external weights has finitely many poles in the intermediate
weight if and only if $\Lambda$ consists of two even and two odd
integers and passes both sets of tests. In that case $J$ is a
Laurent polynomial. With $j_p=[z^p]J$, the polynomial
\begin{equation}\label{spden}
 (\Delta-\Delta_0)^{\lfloor j_0/2\rfloor}
 \prod_{p>0}(\Delta-\Delta_p)^{j_p}
\end{equation}
clears every coefficient and has degree
$\lfloor\sum_i h_i-(c+1)/8\rfloor$.
Every pole has $p\le\max_{\lambda\in\Lambda}|\lambda|-u-v$.
\end{theorem}

\begin{proof}
By \cite[(3.4)]{rib}, a fusion factor of the residue at $(r,s)$
vanishes precisely for
\begin{equation}\label{box}
 \lambda=um-vn,\qquad
 m=1-r,3-r,\ldots,r-1,\qquad n=1-s,3-s,\ldots,s-1 ,
\end{equation}
where $\lambda\in\Lambda$. Here $x_j=2\sqrt U\,P_j$ in the
notation of that reference, and we used symmetry of the ranges.
We may continue the four entries independently: the change from
the four momenta is invertible. More explicitly, with
$\beta^2=-t$ and $\beta_0=u/\sqrt U$, the right side continues
as $\sqrt U(m\beta-n/\beta)$. Two such functions through the
same value have distinct derivatives unless both indices agree.
Continuing one entry along any such function therefore kills
its label identically. Specialization at generic $\Delta$ is
independent of this choice.

\paragraph{Necessity from the outer rows.}
Suppose the pole set is finite. Fix $1\le r<v$ and let $s$ grow
through one parity. At $p=vs-ur$ the label $(r,s)$ has smaller
coordinate $ur<U$. By the two progressions of
\S\ref{sec:first} it is either first or second, without a tie.
In either case its inverse norm is regular and nonzero.
For large $s$ there can be no pole at this $\Delta_p$.
If an earlier label occurs, its numerator must vanish, by
considering its own first level in \eqref{test}. Continue one
entry to kill that label identically. Now at level $rs$ only
$(r,s)$ remains in this group, so its numerator must vanish too.
Thus \eqref{box} has a solution for the prescribed parity.
Taking $r=1$ and, if available, $r=2$ gives precisely the tests
modulo $2v$. Interchanging the axes gives the tests modulo $2u$.
When either modulus exceeds four the four required classes
(up to sign) are disjoint by coprimality. They account for all
four entries, two even and two odd.

\paragraph{The two small cases.}
Up to exchange of axes, only $(u,v)=(1,2),(1,1)$ remain.
For $(1,2)$ the tests already require two even entries.
Take a large even $s$. At $p=2s-2$ the first two labels
$(2,s)$ and $(2s,1)$ arrive together. Each has a norm pole of
order one. Only odd entries can contribute zeros. For every
fixed odd entry and sufficiently large $s$ there is exactly one
solution at each label. At the first, $m=\pm1$ and $n$ is odd,
so reduction modulo four fixes $m$. At the second, $n=0$.
If there is no odd entry we get a double pole. If there is just
one, continue it to kill the first label. The second numerator
has a simple zero, so a simple pole survives. Both contradict
finiteness.

For $(1,1)$ take large $p$ through each parity separately. At
the initial tie $(1,p+1),(p+1,1)$ each integer entry of parity
$p$ contributes one zero on each side. If none exists we again
get a double pole. A single such entry gives a simple pole by the
same deformation unless it is zero. In that last case $p$ is
even. Keep the entry zero, killing both labels. At the next tie
$(2,p+2),(p+2,2)$ the two factors from $m=n=\pm1$ give simple
zeros at each label. Each inverse norm has order three. With
only the new pair retained, \eqref{test} gives a double pole.
This proves the required parity counts in all cases.

\paragraph{Sufficiency and the pole orders.}
The tests give $S_\Lambda=S_{\Lambda_*}$ at every $2u$-th and
$2v$-th root of unity. For a modulus $2d\ge6$ the required four
classes up to sign are disjoint and are those of $\Lambda_*$.
For $2d=4$ the even entries are $0,2$ modulo four and the two
odd entries contribute zero at the primitive roots. At $\pm1$
the parity count suffices. The only shared roots are $\pm1$, where the
derivatives vanish as well. This proves divisibility. Expanding
at infinity now gives, for $p\ge0$,
\[
 j_p=\sum_{\lambda\in\Lambda}
 g\left(\frac{|\lambda|-p-u-v}{2}\right)
\]
with $g$ as in \S\ref{sec:first}, zero off the nonnegative
integers. In particular $j_p\ge0$ for every $p$.
The initial $1$ cancels the sole nonnegative contribution
from $\Lambda_*$. Symmetry gives the degree as
$\lfloor J(1)/2\rfloor$, which is the asserted expression by
expansion at $z=1$:
\[
 J(1)=1+\frac{\sum_{\lambda\in\Lambda}\lambda^2-2(u^2+uv+v^2)}{4uv}
 =2\sum_{i=1}^4 h_i-\frac{c+1}{4}.
\]

For a label $(r,s)$ write $p=|ur-vs|$, $w=ur+vs$.
Let $Z_\Lambda$ count the zeros in \eqref{box}, with multiplicity,
and $\kappa$ be the pole order of the inverse norm.
Multiplying the two finite geometric sums on the fusion grid gives
\[
 Z_\Lambda-Z_{\Lambda_*}
 =\tfrac12[z^0]\,(z^w+z^{-w}-z^p-z^{-p})(J-1)
 =j_w-j_p+\boldsymbol1_{p=0}.
\]
Also $Z_{\Lambda_*}=\kappa+1$. Indeed, using $um+vn$ in the
symmetric grid and subtracting $0,u,v,u+v$ amounts to counting
solutions of $um+vn=0$ on $[-r,r-1]\times[-s,s-1]$.
They are $(av,-au)$, including zero. In fact for $D=\min(ur,vs)$ the count is $2k+1$ if
$kU<D<(k+1)U$, and at $D=kU$ it is $2k$ for $p>0$
and $2k-1$ for $p=0$. Compare the norm count of \S\ref{sec:first}.

At a fixed level cutoff put $\epsilon=t-t_0$ and deform each
entry $\lambda_i$ of $\Lambda$ as $\lambda_i+\epsilon a_i$,
choosing the four slopes
independently to avoid the finitely many grid slopes at that cutoff.
The external momenta, and therefore the weights, vary holomorphically
even when some $x_j=0$. Every vanishing factor has a simple zero.
Thus the multiplier of this label has order
\[
 Z_\Lambda-\kappa=1+j_w-j_p+\boldsymbol1_{p=0}
\]
in $\epsilon$. At any positive index $p$, evaluation at a holomorphic point
through $\Delta_p$ whose slope differs from those of all relevant
nodes gives $O(\epsilon^{-j_p})$. Along this same deformation
we prove the estimate up to the cutoff by induction on the level,
starting with the constant coefficient since $j_p\ge0$. Group the recursion
by limiting node. Other groups are bounded here: each group is
regular away from its point, as follows by integrating the full
coefficient against the Cauchy kernel around that group. Regularity
on the contour follows from interpolation in \eqref{test}.
In the group at $\Delta_p$, the shifted coefficient is
$O(\epsilon^{-j_w})$ by induction, since $w>0$ and the
shifted argument has distinct slope from every node through
$\Delta_w$ by the signed-index test of \S\ref{sec:first}.
The outer denominator costs one order, giving the asserted bound.

To extract the coefficient of $(\Delta-\Delta_p)^{-k}$, $k\ge1$,
integrate the full level coefficient times
$(\Delta-\Delta_p)^{k-1}$ on a fixed small circle about $\Delta_p$.
Only this group contributes. When $p>0$, each residue is
$O(\epsilon^{1-j_p})$ before multiplication by the $(k-1)$-st
power of the node displacement, so the limit vanishes for
$k>j_p$. At $p=0$ use $(\Delta-(c(t)-1)/24)^{k-1}$ in the
integrand on the fixed circle. Now the displacements are $O(\epsilon^2)$ and the residues are
$O(\epsilon^{2-j_0})$, giving zero for $2k>j_0$.
Uniform convergence on the circles follows by interpolation
of the cleared coefficients as in \eqref{test}. This proves \eqref{spden}.
\end{proof}

Nemkov proposed this degree as the pole count and explained how
it would follow from a polynomial normalization of the Fourier
kernel \cite[(107) and the discussion following it]{nem}.
We count repeated poles with multiplicity, as in
\cite[(6.12), Tables 3 and 4]{bfmm}. For example at $u=v=1$,
$\Lambda=(0,0,3,3)$ gives one double pole.
Theorem~\ref{sphere} gives the upper bound.
We prove minimality in \S\ref{sec:sharp}.

At $c=1$ the criterion simply asks for two even and two odd
entries. For instance $x_1=x_2=x_3=x_4=1/2$ gives
$\Lambda=(1,0,1,0)$. Here the elliptic series is one, as in
\cite[\S4.1]{nem}. Indeed continue the entries, up to signs and
order, as $0,\beta,1/\beta,\beta-1/\beta$ with $\beta_0=1$.
These kill all four parity classes of labels.

\section{Excluding other central charges on the sphere}\label{sec:dual}

For general $t=b^2$ write
\[
 c=13+6w,\quad w=b^2+b^{-2},\quad
 h_j=\tfrac14\big((b+b^{-1})^2-\lambda_j^2\big),\qquad
 L=(\lambda_2+\lambda_1,\lambda_2-\lambda_1,
    \lambda_3+\lambda_4,\lambda_3-\lambda_4).
\]
Let $H(\Delta,q)$ be the elliptic series of the four-point Verma
block, with nome $q$ in the sphere convention of \cite[(12)]{hjs}.
In particular we include $16^n$ in the coefficient of $q^n$.
We use this nome throughout this section.

\begin{theorem}\label{all}
At every central charge the following two lists, up to independent
signs and permutation, give $H=1$:
\begin{equation}\label{empty}
 L=(0,b,b^{-1},b\pm b^{-1}).
\end{equation}
Outside the central charges in \eqref{nem} these are all the
finite-pole blocks on the sphere. At the charges in \eqref{nem}
Theorem~\ref{sphere} gives the complete list. In every case
finiteness of the pole set implies a common polynomial denominator.
\end{theorem}

For the two lists in \eqref{empty}, direct substitution gives
$\sum_i h_i-(c+1)/8\in\{0,1/2\}$, so the degree formula also
gives zero here. Nemkov treated $H=1$ at generic charge in \cite[\S4.1]{nem}.
Here we allow all permutations of the four entries of $L$.
The issue is to rule out a nonempty finite set, as predicted in
\cite[Observation 2]{nem}. The key is to pair the two blocks at
central charges $c$ and $26-c$. If both have common denominators,
a differential operator with constant coefficients factors through
the two numerators. We first calculate the coefficient which
detects the obstruction to such a factorization.

\subsection{The first coefficient at infinity}

Cardona \cite[(4.23)]{card} gave the first correction for arbitrary
external weights via the gauge-theory correspondence, using
\cite{billo1}. To compare conventions one interchanges the
first two external weights. See also \cite[(3.7), (6.8)]{bfmm}
for the gauge-theory coefficients and \cite{ddr} for equal weights.
We give a
direct derivation in divisor-sum form, since we need the identity
at every Fourier order.

Write $S=\sum L_i^2$, $T=\sum L_i^4$, $\Pi=\prod L_i$ and put
\[
 A=2S^2-4T,\qquad B=(S-2w)^2-4-A.
\]
\begin{lemma}\label{weighttwo}
For $H=1+a(q)/\Delta+O(\Delta^{-2})$, one has, for $n\ge1$,
\begin{equation}\label{leading}
 a_n=[q^n]a(q)=
 \begin{cases}
   \Pi\,\sigma_1(n)/2,&n\text{ odd},\\
   A\,\sigma_1(n)/32+B\,\sigma_1(n/2)/16,&n\text{ even}.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
The $a_n$ are polynomials in $c,h_1,\ldots,h_4$ of total degree
at most two. Here are details of the degree argument. Work with the
logarithm, whose first Laurent coefficient is the same. Scale all
weights, including $\Delta$, and $c$ by a common parameter $M$.
The formal semiclassical exponentiation theorem for the four-point
block \cite{bdk,gh} bounds each coefficient of the logarithm by
$O(M)$ at infinity for generic parameters. Removing the leading
power and passing to the elliptic series preserves the bound:
the coordinate change is fixed and the logarithms of the prefactors
are affine in the parameters.

To see that one can take Laurent coefficients in this bound,
clear each coefficient of the logarithm by a product of Gram
determinants. Each determinant has total degree equal to its
degree in $\Delta$, with constant leading coefficient in $\Delta$.
Indeed a pairing of words of lengths $j,k$ has degree at most
$\min(j,k)$ by commuting modes. For equal lengths its top part
pairs equal modes only, with factors
$2m\Delta+(m^3-m)c/12$ and the multiplicity factorials.
Thus for a denominator of degree $d$ the numerator has degree at
most $d+1$ by the scaling bound. Division at infinity proves the
assertion.

For clarity, the particular scaling bound just used also has a
direct formal proof. Use the ordered exponential
$\prod_{j\ge1}^{\leftarrow}\exp(z_jL_{-j})$ on a highest-weight
vector, with larger indices on the left. The two primary
functionals on these vectors and the Gram pairing of two such
vectors are exponentials of $M$ times series independent of $M$.
Indeed each series with constant term one multiplies under addition
of the parameters. For the Gram pairing use the diagonal action
on a tensor product. For a primary functional use the Ward rule
for appending a mode on the left: on a vector at level $d$ the
factor is $\Delta+d+jh_i-h_k$, additive under the diagonal action
since the levels also add. The logarithms are therefore additive
polynomials coefficientwise, hence linear.

Use as reference pairing the diagonal matrix $G_0$ with generating
kernel $\exp(M\sum_j d_j z_j z'_j)$, where
$d_j=2j\Delta+(j^3-j)c/12$ before scaling, nonzero at generic
parameters. Let $G$ be the scaled
Gram matrix and $u,v$ the two scaled functional columns in the PBW
basis, level by level. In the block replace $G^{-1}$ by
$G_0^{-1}(GG_0^{-1})^l$. For nonnegative integer $l$ this joins
the two end series with $l$ Gram kernels in between. Each join
matches powers of the same mode $j$, with factor $k!/(Md_j)^k$
for power $k$. Mark the level at one join by the cross-ratio.
The logarithm retains just connected diagrams: expanding the
exponentials gives a factor $M$ per vertex and the factorial
counts the matchings of its half-edges across each join.
Separating connected components gives the exponential formula.
Each edge costs $M^{-1}$, so a connected term has degree at most
one. All sums at fixed level and $l$ are finite by level conservation.

This remains true at $l=-1$. At level $n$, conjugating $GG_0^{-1}$
by the diagonal factors $M^{j/2}$ for words of length $j$
(dividing on the left) gives $I+O(M^{-1/2})$ by the top pairing
above. With the same diagonal matrix inserted at the two ends,
each end vector is $O(M^{n/2})$, since a word of length $j$
contributes at most $M^j$ before division by $M^{j/2}$.
The upper degree bound $n$ is thus uniform in $l$.
Hence at fixed level every Laurent coefficient in $M^{-1/2}$
of the power, and thus of the logarithm of the normalized series,
is polynomial in $l$ by the binomial expansion. All coefficients
above degree one vanish on the nonnegative integers and hence
at $-1$, where we recover $G^{-1}$.

By the fusion formula $a_n$ is symmetric in the four $L_i$.
It is even in each for even $n$ and odd in each for odd $n$, since
each residue has a symmetric grid with $rs$ entries per
factor and the levels in a recursion path sum to $n$. Thus for odd $n$ only a multiple of $\Pi$ is possible.
For even $n$ we have a polynomial of degree at most two in
$w,L_1^2,\ldots,L_4^2$. It vanishes at \eqref{empty}, since
the four entries annihilate the four parity classes of residues
at generic $b$ and one can specialize at generic $\Delta$.
There $S=2w\pm2$ and $T=S^2/2$. Subtract a multiple of $A$ to
remove $T$. What remains is divisible by both $S-2w-2$ and
$S-2w+2$, so only $A,B$ are needed.

It remains to determine the constants. A single torus block
suffices. At $c=0,h=2$ take
$\rho(u,v)=\langle u,L_{d_v-d_u}v\rangle/\Delta$.
Indeed \eqref{ward} is just the Virasoro bracket with no central
term. At level $n$ this is $(1+n/\Delta)$ times the Gram form,
so the character derivative gives
$Z=1+\Delta^{-1}\sum_{n\ge1}\sigma_1(n)q^n$.

Use the two Poghossian identities \cite{pogh,hjs}, specialized
at generic $\Delta$ by rationality. For
$L=(z\pm(b+b^{-1})/2,z\pm(b-b^{-1})/2)$, taking both signs in
each pair, \cite[(13)]{hjs} gives the torus series at the same
nome and internal weight, with $h=(b+b^{-1})^2/4-z^2$.
Choose $b,z$ for $c=0,h=2$. Then $\Pi=h(h-1)=2$,
$A=16\Pi$ and $B=0$.
For $L=(0,b^{-1},z+1/(2b),z-1/(2b))$,
\cite[(13)--(15)]{hjs} gives torus nome $q^2$,
$b'=\sqrt2 b$, $\Delta'=\Delta/2+\mathrm{const}$ and
$h'=(b'+1/b')^2/4-z^2/2$.
Choose $b,z$ for $13+6((b')^2+(b')^{-2})=0$ and $h'=2$.
Here $A=0$ and $B=16h'(h'-1)=32$. These evaluations
give \eqref{leading}.
\end{proof}

\subsection{Complementary central charges}

Let $H^\vee$ denote the series at $26-c$ with external weights
$1-h_j$. We use the finite-level inversion identity of Cai, Jin,
Sun and Wu \cite[(10)]{cjsw}. In elliptic coordinates it reads
\begin{equation}\label{dual}
 [q^n]\,H(z,q)H^\vee(1-z-n,q)=\boldsymbol 1_{n=0}.
\end{equation}
In the ordinary cross-ratio $x$ the left side of their identity
is the residue of the product of the full blocks times $\dd x$.
The two leading powers multiply to $x^{-1-n}$.
By the elliptic prefactors \cite[(44)--(46)]{nem} the product times
$\dd x$ becomes
\[
 (16q)^{-n}H(z,q)H^\vee(1-z-n,q)
 \frac{\dd x}{x(1-x)\theta_3(q)^4}.
\]
The last fraction is $\dd q/q$. Taking the residue with
$s=z+n$ in \cite[(10)]{cjsw} and multiplying by $16^n$ gives
\eqref{dual}. The identity extends to all parameters at generic
$z$ by rationality at each level.

One can also see \eqref{dual} directly from the sphere recursion
of \S\ref{sec:first}.
Work at generic $b$ and put $b^\vee=ib$ and
$\lambda_j^\vee=i\lambda_j$. For each label $(r,s)$, set
$e=rs$ and $x=\delta_{rs}$. Then $x^\vee=1-x-e$.
The residue multipliers agree: reversing the second grid index
in the fusion product leaves the factor $i^{4e}=1$. In the
inverse norm the factor $i^{2-4e}=-1$ cancels the sign from
replacing the $2r-1$ factors at second index $s$ by those at
$-s$ for $1-r\le m\le r-1$.

Induct on $n>0$. The two pole lists meet only at equal labels
with $e=n$: compare the coefficients of $b^2,b^{-2}$, then use
$1-n-x^\vee=x+e-n$. At $z=x$ with $e<n$ the residue in
\eqref{dual} is the multiplier times the expression at level
$n-e$ and argument $x+e=\delta_{r,-s}$, hence zero. The dual
poles are treated in the same way. For $e=n$ only the two end
terms contribute, with opposite residues since the second
argument has derivative $-1$. The coefficient vanishes at
infinity, proving the identity.

\begin{lemma}\label{both}
If both series admit common polynomial denominators in the
internal weight, then $\Pi=A=B=0$.
\end{lemma}
\begin{proof}
Choose monic denominators $P,P^\vee$ of degrees $d,e$.
Write $P(z)H(z,q)=\sum p_n(z)q^n$ and likewise for the dual.
Use the Euler operator $D=q\,\dd/\dd q$ and form
\[
 \mathcal P=\sum_{n\ge0}q^n p_n(D),\qquad
 \mathcal Q=\sum_{n\ge0}p_n^\vee(1-D)q^n.
\]
Since $Dq^n=q^n(D+n)$, identity \eqref{dual} gives
$\mathcal Q\mathcal P=P^\vee(1-D)P(D)$ with constant coefficients.
The operator $\mathcal P$ is monic of order $d$ since $H=1+O(1/z)$.
If $d=0$, then $H=1$ and $a(q)=0$. Otherwise its next coefficient is the
coefficient of $z^{d-1}$ in $P$, plus $a(q)$.

We show that $W=\exp(-\sum_{n\ge1}a_n q^n/n)$ is a polynomial.
This is immediate for $d=0$, so take $d>0$.
Consider operators over $\CC[[q]]$ modulo left multiples of
$\mathcal P$. Division by this monic operator gives the basis
$1,D,\ldots,D^{d-1}$ of the quotient. Left multiplication by
$D$ acts on columns by $D+C(q)$, where the trace of the companion
matrix $C$ equals $\tr C(0)-a(q)$. Let $Y$ have as columns
the remainders of $1,D,\ldots,D^{d+e-1}$. Our constant-coefficient
relation gives
\[
 DY+C(q)Y=YJ
\]
for a constant matrix $J$. The row $y$ of maximal minors therefore
satisfies $Dy+(\tr C)y=yJ_d$, where $J_d$ acts on exterior
products by applying $J$ in one slot and summing over slots.
Thus $D(Wy)=(Wy)(J_d-(\tr C(0))I)$. A series solving this
constant matrix equation has nonzero coefficients only at
nonnegative integer eigenvalues. The first minor is one, so $W$
is a polynomial as claimed.

Factoring $W=\prod_j(1-\alpha_j q)$ gives $a_n=\sum_j\alpha_j^n$.
By \eqref{leading} these coefficients grow at most polynomially.
Consequently $-DW/W$ has no pole inside the unit disk, so every
$|\alpha_j|\le1$ and $a_n$ is bounded. The odd coefficients force
$\Pi=0$. At $n=2m$ and $n=4m$ with $m$ odd, boundedness as
$m$ grows gives $3A+2B=7A+6B=0$. Hence $A=B=0$.
\end{proof}

\subsection{Proof of Theorem~\ref{all}}

For $t\notin\mathbb Q$ all labels are distinct. For each of
$r=1,2$ and each parity of $s$ the residue must vanish for
arbitrarily large $s$. Thus some $L_i$ equals $mb+n/b$ with
$m=1-r,3-r,\ldots,r-1$ and $n\equiv1-s\bmod2$.
Since the representation by integer $m,n$ is unique, the four
parity pairs use different entries. Reversing the axes forces
$|n|\le1$ as well, giving exactly \eqref{empty} up to signs.

For $t=-u/v$ the assertion, including the common denominator,
is Theorem~\ref{sphere}.

Finally let $t=u/v>0$ be rational and take $b=u/\sqrt U$,
$u\le v$. Assume finiteness. The four numbers $\sqrt U L_i$
must satisfy the same parity and congruence tests as $\Lambda$
in Theorem~\ref{sphere}. Indeed the fusion grid now has $um+vn$
in place of $um-vn$, unchanged as a set with multiplicities.
The outer-row argument applies with $p=ur+vs$, since fixed
$r<v$ and large $s$ again give one of the first two labels with
regular nonzero norm factor. Only the label at the other end of
the finite progression can precede it, and a tie would require
$v\mid r$. For $(u,v)=(1,2)$ the tied labels
$(2,s),(2s,1)$ now have $p=2s+2$. For $(1,1)$ the first and
second ties have smaller coordinate one and two, respectively,
with partners $p-1,p-2$ instead of $p+1,p+2$.
The norm orders and parity counts in the two small cases are
unchanged, with $m=-n=\pm1$ giving the two zeros for a zero
entry at the second tie. The slope test for two distinct grid functions
through the same value is unchanged too.

The complementary parameters are $ib,i\lambda_j$, so
Theorem~\ref{sphere} gives a common denominator on the dual side.
On the original side each fixed $p=ur+vs$ has finitely many
labels. Thus finiteness gives a common denominator there too.
Lemma~\ref{both} applies. Taking absolute values of the real
integers $\sqrt U L_i$, at least one entry is zero, and the sum
of squares is $2(u^2+v^2\pm uv)$. One entry is $v$: it is
congruent to $v$ modulo $2v$ by the first test (by odd parity
when $v=1$), and the sum of squares is less than $9v^2$.
Write the four entries as $0,v,a,d$. The equation $A=0$
gives
\[
 (d^2-(a+v)^2)(d^2-(a-v)^2)=0.
\]
After choosing signs we have $d=a+v$ and
$a^2+va=u^2\pm uv$. The two roots are $u,-v-u$ for the plus sign and
$-u,u-v$ for the minus sign, allowing coincidence. Thus we recover \eqref{empty}
in every case. Conversely the four parity classes are killed
identically for these lists, as in Lemma~\ref{weighttwo}.
\hfill$\square$

\section{Sharpness of the sphere denominator}\label{sec:sharp}

\begin{theorem}\label{sharp}
In Theorem~\ref{sphere}, \eqref{spden} is the least common
denominator. Thus the degree predicted in \cite[(107)]{nem}
is attained, with multiplicities.
\end{theorem}

The difficulty is cancellation between labels with the same
limiting pole. Even at the first level where the order count
allows the proposed multiplicity, the leading terms can sum to
zero. We retain the slope of one external parameter as a second
variable. Fusion zeros then force a polynomial on two triangular
arrays of points. The only possible cancellation is a zero of
a Jacobi polynomial. A second level replaces it by the next
polynomial of the same family.

\subsection{Two triangles}

Write $z^{\underline i}=z(z-1)\cdots(z-i+1)$ and
$z^{\overline i}=z(z+1)\cdots(z+i-1)$. Fix $D,E>0$.
For $d\ge0$ a polynomial of total degree at most $d$ vanishing at
\begin{equation}\label{tri}
 (i,j),\quad (-D-i,-E-j),\qquad i,j\ge0,\quad i+j<d
\end{equation}
for integer $i,j$ is a scalar multiple of
\[
 Q_d(x,y)=\sum_{i=0}^d
 \frac{(-1)^i\binom di x^{\underline i}y^{\underline{d-i}}}
 {D^{\overline i} E^{\overline{d-i}}}.
\]
Indeed the first triangle leaves only the terms of degree $d$
in the falling-factorial basis, by evaluating in increasing
total degree. Apply the backward differences of orders
$i,d-1-i$ at $(-D,-E)$ for $0\le i<d$. The coefficients of
indices $i,i+1$ are the only ones remaining and their ratio
(successor over predecessor) is
$-(d-i)(E+d-i-1)/((i+1)(D+i))$.
Conversely, at $(-D-r,-E-s)$ the sum, up to a common sign, is
the alternating binomial sum of
$(D+i)^{\overline r}(E+d-i)^{\overline s}/
 (D^{\overline r} E^{\overline s})$,
which vanishes for $r+s<d$.

Let $Q_d^{\rm top}$ denote the homogeneous part of degree $d$.
Then $Q_d^{\rm top}(1,-1)\ne0$, since all terms have the same sign.
Also $Q_d^{\rm top}(1,1)$ and $Q_{d+1}^{\rm top}(1,1)$ cannot
both vanish. In fact, with
$\omega(t)=t^{D-1}(1-t)^{E-1}$, Leibniz's rule gives
\[
 \left.\frac1{\omega(t)}
 \frac{\dd^d}{\dd t^d}\bigl(t^d(1-t)^d\omega(t)\bigr)\right|_{t=1/2}
 =2^{-d}D^{\overline d}E^{\overline d}
   \sum_{i=0}^d\frac{(-1)^i\binom di}{D^{\overline i}E^{\overline{d-i}}}.
\]
Before evaluation these are orthogonal polynomials of degree
$d$ on $(0,1)$ with weight $\omega$, by integration by parts.
Their monic versions satisfy the three-term recurrence: in
$tP_d$ only $P_{d+1},P_d,P_{d-1}$ occur by orthogonality, and
for $d\ge1$ the last coefficient is
$\|P_d\|^2/\|P_{d-1}\|^2>0$. Hence two successive polynomials
cannot vanish at the same point. For $D=E$ symmetry therefore
excludes a zero at $1/2$ in every even degree.

Here is the precise placement used below. On the two sides
$Y=W_+-2Ul$ and $Y=-W_-+2Ul$, $0\le l<d$, suppose $X$
takes the $d-l$ values spaced by $4U$ and centered at $C_+$
and $C_-$ respectively. Assume
$|C_\pm|+2U(d-1)<W_\pm$. Put
\begin{align*}
 x&=(Y-W_++X-C_++2U(d-1))/(4U),\\
 y&=(Y-W_+-X+C_++2U(d-1))/(4U).
\end{align*}
These are \eqref{tri}, with
\[
 (D,E)=\frac{1}{4U}
 (W_++W_-+C_+-C_-,W_++W_- - C_++C_-)-(d-1)(1,1).
\]
Both parameters are positive. The coefficient of $Y^d$ is
governed by the direction $(1,1)$, that of $X^d$ by $(1,-1)$.

We will also need a one-sided enlargement. Suppose a nonzero
solution of degree at most $d$ has zero $Y^d$ coefficient.
Increase $d$ by one and each $W_\pm$ by $2U$. This leaves
$x,y,D,E$ unchanged. Suppose a polynomial of degree at most
$d+1$ vanishes at the old points and has the prescribed $d+1$
new zeros on just one of the two new rows, where its restriction
is not identically zero. Its $Y^{d+1}$ coefficient is nonzero.
Indeed, on that row both restrictions have the same $d+1$
distinct zeros and are nonzero, since for $Q_{d+1}$ the leading
coefficient in $X$ is proportional to
$Q_{d+1}^{\rm top}(1,-1)\ne0$. Subtract the corresponding
nonzero multiple of $Q_{d+1}$. Dividing the difference by the
row's linear factor in $Y$ preserves all old zeros and gives a
solution of the old problem, so the difference contributes zero
to the coefficient in question.

\subsection{A polynomial in the slopes}

We prove Theorem~\ref{sharp} at one $p$ at a time. In counting
zeros and multiplicities we need only the
two entries of $\Lambda$ of parity $p+u+v$, since all grid
values \eqref{box} at $p$ have this parity. Take absolute values
and write these entries as $\lambda_1,\lambda_2$, ordered so that
\[
 n_i(p)=g\big((\lambda_i-p-u-v)/2\big),\qquad
 a=n_1(p)\ge b=n_2(p),\qquad j_p=a+b .
\]
The same two entries suffice at every subsequent collision
because $w$ has the parity of $p$. Vary $\beta=\beta_0 e^\epsilon$,
and continue the external entries with arbitrary slopes, writing
$X$ for the slope of $\lambda_2$. The grid functions have slopes
$um+vn$. Use a moving internal weight
\[
 \Delta=\frac{c(\epsilon)-1}{24}
            +\frac{(p+\epsilon Y)^2}{4U}.
\]
A label with $w=ur+vs$ is at slope $Y=\pm w$ according to
the sign of $ur-vs$ for $p>0$, and gives both signs for $p=0$.
Its level is $(w^2-p^2)/(4U)$. We call $w$ its endpoint.

Here are the rules for the resulting polynomial. First take
$p>0$, $j_p>0$, and fix a level $N$. Clear the $m$ nodes at $p$
up to that level as in \eqref{test}. We use levels with $m\ge j_p$. For generic $Y$ the expression
\begin{equation}\label{leadpoly}
 \lim_{\epsilon\to0}\epsilon^{j_p} H_N^{\rm s}(\Delta)
 \prod_{\text{nodes }i}(Y-Y_i)
\end{equation}
extends to a polynomial of total degree at most $m-j_p$ in the slopes.
Here $H_N^{\rm s}(\Delta)$ denotes $[q^N]H(\Delta,q)$,
with all parameters deformed, and $Y_i$ are the node slopes.
Indeed the cleared function is jointly holomorphic in the
parameters by interpolation. Its Taylor terms of degree below
$m-j_p$ vanish by the moving-point bound in \S\ref{sec:sphere},
applied on the open set of generic directions. In particular,
writing $F=H_N^{\rm s}\prod_i(\Delta-x_i)$, the extension is
$(2U/p)^m[\epsilon^{m-j_p}]F$ along the indicated paths.
Thus the expression depends only on the first derivatives, even
on special paths. Its coefficient of $Y^{m-j_p}$ is nonzero
exactly when the specialized pole has order $j_p$, by taking
only the internal displacement in this Taylor term.
By the total degree bound this coefficient is independent of
all external slopes. We may therefore work in $X,Y$ with the
other slopes fixed at generic values unless specified otherwise.

To evaluate this polynomial on a row $Y=Y_i$, take the exact
moving node in the cleared function before taking the Taylor term.
Then use \eqref{test}. Each solution of \eqref{box}
for $\lambda_2$ forces a zero at the corresponding $X$: continue
that entry exactly along the grid function to delete the
residue. Slopes are distinct within a row. If a row vanishes
identically, we divide out $Y-Y_i$ and decrease $m$ by one.
This leaves the coefficient of the highest allowed power of
$Y$ unchanged. To check a row for nonvanishing, the
multiplier has order $1+j_w-j_p$ for generic slopes, so we need
only check whether the shifted coefficient, evaluated at the
transverse shifted point, has a nonzero limit after multiplication
by $\epsilon^{j_w}$. In particular this holds at the label's own
level if $j_w=0$.

\subsection{The central node}

Suppose $p=0$ and $a+b\ge2$. The endpoints are $2kU$ at levels
$k^2U$. Each contributes the two rows $Y=\pm2kU$. Write
$\eta\in\{0,1\}$ for the parity of $a-b$, and put
$K=a-\eta$, $d=K-b$, which is even and nonnegative. Use
level $K^2U$. Here
\[
 j_{2kU}=(a-k)_++(b-k)_+\ \ge\eta\qquad(0\le k\le K),
\]
where $z_+=\max(z,0)$. All subsequent colliding labels also
have endpoints of this form with increasing $k$, by
\S\ref{sec:first}. Their level costs telescope as differences
of squares. In the moving-point induction of \S\ref{sec:sphere}
we may therefore use $j_{2kU}-\eta$ throughout: the differences
are unchanged and the exponents $j_{2kU}-\eta$ remain nonnegative,
so the estimates still cover the constant term and the bounded
contributions from other groups. At the central
node the loss of two orders in the outer denominator is balanced
by the extra order in the multiplier.

Consequently the polynomial test applies with $2K$ linear
factors in $Y$, and exponent $a+b-\eta$ in place of $j_p$.
More explicitly, expand in $\Delta-(c(\epsilon)-1)/24$ with
weight two, the other variables having weight one. The first
possible weighted degree is $2K-(a+b-\eta)=d$. Substitution
gives a polynomial even in $Y$ of degree at most $d$ in all
slopes, namely $(4U)^K[\epsilon^d]F$ with the $K$ nodes
cleared. Its $Y^d$ coefficient detects order $(a+b-\eta)/2$.
At $k=K$ the two rows are nonzero for generic slopes, since
$j_{2KU}=\eta$ and the shifted level is zero.

For entry $i$ the number of zeros at $k$ is $(k-n_i(0))_+$.
To see this, increase $\lambda_i$ by a sufficiently large
multiple of $2U$. The tests are preserved, its zeros disappear,
and its contribution to $j_{2kU}-j_0$ becomes $-k$. Subtraction
in the zero count of \S\ref{sec:sphere} gives the formula.
Thus for $k=K-l$ entry two gives $d-l$ zeros when $0\le l<d$.
They are spaced by $4U$, since $um-vn$ is fixed and the two
indices have prescribed parities. The rectangle cuts out an
interval in this progression. Its center stays fixed as $k$
increases: translating any solution by $\pm(v,u)$ gives slopes
shifted by $\pm2U$, and the count grows by one. These are the
two triangles with $W_\pm=2KU$ and identical centers, since
the two rows come from the same label. Every slope in a row
has absolute value strictly less than its endpoint. Hence $D=E$
and the even-degree case above proves the assertion, including
the immediate case $d=0$.

\subsection{The two branches for a positive index}

Let $p>0$ and $j_p=a+b>0$. Use $A,B$ from \eqref{local}
at $\sigma=-1$. The branches are indexed by $I=A,B$,
distinguished even if equal. Write
\[
 w_I(l)=p+2(I+lU),\qquad l=0,1,\ldots .
\]
The rows of the first branch have slopes $-w_A(l)$, those of the
second $w_B(l)$, since $ur-vs$ equals $-p$ and $p$, respectively.
For each entry there are bits $c_{Ii}$ such that
\begin{align}
 n_i(w_I(l))&=(n_i(p)-l-c_{Ii})_+,\notag\\
 Z_{Ii}(l)&=(l+c_{Ii}-n_i(p))_+,\qquad
 c_{I1}+c_{I2}=1+\boldsymbol1_{I=U}.\label{bits}
\end{align}
Here $Z_{Ii}(l)$ counts the zeros from entry $i$ at this label.
For the first formula write
\[
 (\lambda_i-p-u-v)/2=u f+v g_0+(s-1)U,
 \quad 0\le f<v,\quad 0\le g_0<u.
\]
There is a unique such triple of integers, and $n_i(p)=s_+$.
Subtracting $A$ requires borrowing $U$ precisely when $uf<A$,
which defines $c_{Ai}$, and likewise $c_{Bi}=\boldsymbol1_{vg_0<B}$.
Subtracting $lU$ costs another $l$. Increase $\lambda_i$ by a
large multiple of $2U$ as in the central case. Its contribution
to $j_{w_I(l)}-j_p$ becomes $-l-c_{Ii}$, proving the second
formula by subtraction. Increasing both entries makes the grid
zero-free. Since the norm order here is $2l+\boldsymbol1_{I=U}$,
the last identity follows.

Set
\[
 \gamma_I=c_{I1}-\boldsymbol1_{I=U},\qquad
 R=\gamma_A+\gamma_B,\qquad d=(a-b-R)_+,\qquad m=a+b+d .
\]
Thus $\gamma_I=0$ on a boundary $I=U$, and
$c_{I2}=1-\gamma_I$ on either branch.
We find a level giving a nonzero polynomial in \eqref{leadpoly}
with $m$ effective rows, that is, rows retained after removing
any identically vanishing extra row as specified below.
For an endpoint $W$ we use level $N=(W^2-p^2)/(4U)$.
The following cases specify $W$ and verify nonvanishing.

\paragraph{Odd $m=2k-1$.}
Here $k=a$. Either $R=1$ and $a>b$, or $R=2$ and $a=b+1$.
Take the earlier of the endpoints $w_I(k-1)$ with $j_{w_I(k-1)}=0$.
By \eqref{bits} the internal choices with $j=0$ are precisely those with
$\gamma_I=1$. A boundary choice also has $j=0$ but comes later.
The chosen row has nonzero restriction by the direct residue test.
If the other endpoint precedes it, the other row vanishes
identically in the leading polynomial. Indeed its $j$ is positive
and there is no shifted collision by $W$. In this case both branches are internal. For the earlier branch
$I$ and later branch $I'$, the next smaller coordinate at
$w_I(k-1)$ is $\min(U-I,I')>I'-I$, by reduction modulo $u,v$.
Thus the shifted coefficient is bounded. Divide out this extra
row if present. There are now $k$ rows on the chosen branch and
$k-1$ on the other.

\paragraph{Even $m=2k$ with a boundary.}
Here $k=a$. Use $W=p+2kU$, the endpoint of a boundary label
with $j_W=0$. Again the direct test applies, and both branches
have $k$ rows.

\paragraph{Even $m=2k$ with $A,B<U$.}
Here the two possible endpoints for a second step are
\[
 T=p+2kU,\qquad S=p+2(A+B+(k-1)U).
\]
Both lie strictly between the last pair $w_I(k-1)$ and the
next pair $w_I(k)$. Take the earlier of $T,S$ with $j=0$.
For clarity, subtracting $A$ and $B$ borrows independently in
the formula above, so
\[
 j_T=(a-k)_++(b-k)_+,\qquad
 j_S=(a-k+1-R)_++(b-k-1+R)_+.
\]
For $a=b$ we have $k=a$ and $j_T=0$.
For $a>b$ the possibilities are $R=0$, $k=a$, $j_T=0$,
or $R=2$, $a\ge b+2$, $k=a-1$, $j_S=0$.
In all cases \eqref{bits} gives $j=1$ at both last rows.

At each last row the two first shifted labels have smaller
coordinates $U-I,I'$ and hence endpoints $T,S$. They are
distinct since $A+B=U$ is impossible for internal offsets.
The shifted label ending at $W$ has regular nonzero norm
factor and zero-free numerator by the order identity
$1+j_W-1=0$. It contributes a nonzero term of order
$\epsilon^{-1}$ at the transverse evaluation. If an earlier
endpoint intervenes, its $j$ is positive and it cannot contribute
to that order. Indeed it has no further collision before or at
$W$: the gap in half-endpoints $|U-A-B|$ is less than
$\min(A,B)$ if $T$ is earlier and less than
$\min(U-A,U-B)$ if $S$ is earlier. These minima are the next
offsets at $T,S$ respectively. The cost of successive labels
adds as the telescoping difference of squares. Thus the shifted
leading term survives and the polynomial is nonzero.

\paragraph{The triangular arrays.}
If $d=0$ the nonzero polynomial is a constant and we are done.
Otherwise the effective branch lengths just found are
$a-\gamma_B$ and $a-\gamma_A$, respectively. Thus
\eqref{bits} gives $d,d-1,\ldots,1$ zeros from the second entry
on the last $d$ rows of each branch, starting at its outer end.
As at the central node the slopes have spacing $4U$, fixed
center on each branch, and absolute value less than the endpoint.
We obtain exactly the two triangular constraints of \eqref{tri}.
If the coefficient of $Y^d$ is nonzero the order is attained.

\subsection{Recovering a cancelled leading term}

Suppose this coefficient vanishes. Necessarily $d\ge1$.
We exhibit a new level with
one additional effective row. That row is the next in its branch,
so carries $d+1$ zeros from entry two. It suffices to show a
nonzero restriction there. The old triangular constraints still
hold since they came from the fusion grids, independently of
the level. The one-sided enlargement then proves the result.

If $m=2k$ and the branches do not tie, use the earlier next
endpoint $w_I(k)$. It has $j=0$: for internal branches either
$R=0$, $k=a$ or $R=2$, $k=a-1$, and with one boundary
$R=0$, $k=a$. Thus the direct residue test applies.
If $m=2k-1$ with a boundary, take the next endpoint $p+2kU$.
Again $j=0$ and there is exactly one new row.

If $m=2a-1$ with both branches internal, $R=1$. The extra row
is the other branch at index $a-1$, including when it was
divided out earlier. It has $j=1$. Use the earlier of
$p+2aU$ and $p+2(A+B+(a-1)U)$. Both have $j=0$ by the
formulas for $T,S$ at $k=a$. Thus the very first shifted label
gives a nonzero leading term on the extra row, as in the even
case above.

Finally let $A=B=U$, so $p$ is a positive multiple of $U$.
Here $k=a$ and the two new labels at index $a$ arrive together.
They have $j=0$ and each has one zero from entry one. These
two zeros have distinct slopes. Indeed write
$\lambda_1=p+2(a-1)U+x+y$ with $x/u,y/v$ positive odd integers
and $0<x,y<2U$, using the representation for $n_1(p)=a$.
The two solutions $(um,-vn)$ are
\[
 ((a-1)U+x,(a-1)U+p+y),\qquad
 ((a-1)U+p+x,(a-1)U+y).
\]
The slopes differ by $2p$. Continue entry one along the grid
function at the first label, deleting it. At the second the zero
is simple, so the direct test still gives a nonzero restriction.
Fixing this slope leaves the coefficient of $Y^{d+2}$ unchanged.
Dividing out the deleted row reduces the degree bound to $d+1$.
This leaves exactly one new row and completes the proof of
Theorem~\ref{sharp}.\hfill$\square$

\subsection{A sharp restriction on the central charge}

\begin{corollary}\label{chargecap}
Suppose the four-point sphere block has exactly $K\ge1$
distinct pole locations. Then $\max(u,v)\le2K+2$, and equality
is possible for every $K$.
\end{corollary}
\begin{proof}
By Theorem~\ref{all} take $u\le v$. Suppose $v\ge2K+3$.
Take $s=1,2$ separately, and in each parity take
$1\le r\le2K+2$. The $K+1$ values $|ur-vs|$ in each group
are positive since $r<v$, and distinct since a collision of two
would require $v\mid (r+r')/2$. At least one is absent as a pole.
Its label must have a fusion zero, by the outer-row argument
in \S\ref{sec:sphere}: its smaller coordinate is less than $U$,
so there is at most one earlier label and no tie.
But modulo $v$ each entry is $0$ or $\pm u$, forcing
$m=0,\pm1$ in \eqref{box} since $|m|\le v-2$.
Since $v\ge5$ the four classes are disjoint up to sign.
Thus the four groups require, up to signs and order,
$0,u,v,v\pm u$. This gives no poles.
For equality take $u=1$, $v=2K+2$,
$\Lambda=(0,v-1,v,2v-1)$. The tests hold, and for $p\ge0$
one has $j_p=1$ for $p=0,2,\ldots,v-2$ and zero otherwise.
The central exponent is zero and the remaining $K$ poles are
simple.
\end{proof}

\subsection{The one- and two-pole lists}

Fix a denominator degree $k\ge1$, counting poles with multiplicity.
The number of distinct locations is at most $k$, so by
Corollary~\ref{chargecap} we need only consider coprime
$1\le u\le v\le 2k+2$. By the formula for $J(1)$ in
\S\ref{sec:sphere}, enumerate the sorted nonnegative quadruples with
\[
 \sum_{\lambda\in\Lambda}\lambda^2
 =2(u^2-uv+v^2)+4uv\,j,\qquad j=2k,\ 2k+1,
\]
and retain exactly those passing the parity and congruence tests.
For $k=1,2$ this gives $16,45$ rows respectively, or $29,85$
if we distinguish the two orders of the axes.

In the convention of \cite[(6.4)]{bfmm} the deformation ratio
is our $t_0=-u/v$ and the unordered absolute masses are
$\Lambda/(2v)$. Exchange $u,v$ for the reciprocal ratio.
Up to signs and permutations of the masses, Tables 1 and 2 there
contain all $29$ degree-one rows, and Tables 3 and 4 list
$74$ of the $85$ degree-two rows. The following table gives the
eleven missing rows up to exchange of axes. The column $\Lambda'$
gives the sorted absolute entries after interchanging $x_1$ and
$x_3$ in the displayed representative.
\[
\begin{array}{c|c|c|c|c}
 (u,v)&\Lambda&\Lambda'& (r,s)\text{ at the two poles}&
                 \text{grid choices}\\ \hline
 (1,1)&(0,1,1,4)&(1,2,2,3)&(2,2),(4,2)&(0,0),(1,-3)\\
 (1,3)&(0,1,3,8)&(2,3,5,6)&(4,2),(2,2)&(0,0)\\
 (1,4)&(0,3,4,9)&(1,4,5,8)&(2,1),(8,1)&(-1,-1)\\
 (2,3)&(0,2,3,11)&(3,5,6,8)&(2,2),(6,2)&(0,-1)\\
 (2,5)&(0,2,5,13)&(3,5,8,10)&(4,2),(2,2)&\text{none}\\
 (3,4)&(0,4,9,11)&(1,3,8,12)&(2,1),(4,2)&\text{none}
\end{array}
\]
Each row contains a zero, so signs and permutations do not affect
$\Lambda'$. Every $\Lambda'$ occurs in the cited tables. Thus
the eleven rows are missing for a fixed channel but add no new
orbits under permutations of the external insertions.

The last two columns give a direct check of the two simple poles
in each case. For each grid choice $(m,n)$ continue the entry
$um-vn$ along its grid function as in \S\ref{sec:sphere}, using
generic slopes for the remaining entries. For each displayed
label $(r,s)$ let $p=|ur-vs|$. Among labels at this $p$ through
level $rs$, all others contain a chosen grid point and disappear.
At the displayed label the numbers of numerator and norm zeros
agree, with simple zeros in each product. Thus \eqref{test}
gives a pole first appearing at level $rs$. For example, in the
fourth row the two labels at $p=6$ are $(3,4)$ and $(6,2)$
through level twelve. The choice $(0,-1)$ removes $(3,4)$.
At $(6,2)$ the numerator zero at $(3,1)$ balances the single
norm zero. The later of the two poles first appears at level
twelve in this row and at level eight in the other five.

\paragraph{AI assistance.} Generative AI tools assisted with proof exploration, verification code, and editing. The author is responsible for the paper's entire content.
\end{document}